\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Pseudorandom generators against circuits under affine access to Impagliazzo's permutation oracle},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\bits}{\{0,1\}}
\newcommand{\Ft}{\mathbb{F}_2}
\newcommand{\Fk}{\mathbb{F}_{2^k}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\bit}{\mathrm{bit}}
\newcommand{\lo}{\mathrm{lo}}
\newcommand{\hi}{\mathrm{hi}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ReD}{\mathrm{Re}}
\newcommand{\IND}{\mathrm{IND}}
\newcommand{\acc}{\mathrm{acc}}
\newcommand{\rej}{\mathrm{rej}}
\newcommand{\spn}{\mathrm{span}}
\newcommand{\badm}{\mathrm{bad}}
\newcommand{\tO}{\widetilde{O}}
\newcommand{\hO}{\widehat{O}}

\title{Pseudorandom generators against circuits under affine access to Impagliazzo's permutation oracle}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Impagliazzo (CCC 2011) constructed an oracle relative to which NP is easy on average but not in BPP: random permutations and a helper that answers NP questions but hides the permutations on nested random sets. We add queries to the characteristic-2 multilinear (affine) extension of the oracle, as in algebrization. Let an oracle consist of independent random permutations $F_N$ and any helper that, for every polynomial $t$ and all large $N$, is on strings of length at most $t(N)$ a function of everything except a uniformly random rearrangement of $F_N$ on a hidden set of superpolynomial size, with $F_N$ and the hidden set independent of the other permutations. We prove that relative to the extension of such an oracle there is a polynomial-time pseudorandom generator with one bit of stretch: with probability 1, for every $d$, every polynomial-size oracle circuit has advantage at most $N^{-d}$ at all but finitely many output lengths $N$. It is also one-way against such circuits. Impagliazzo's permutation oracle satisfies the hypothesis, and a general form for tables with exchangeable hidden rearrangements covers his injection oracle as well, with its range sets fixed as in this note.
\end{abstract}

\noindent{\small\emph{This note is a preprint. Its results may later be combined into a longer paper on relativized worlds in average-case complexity.}}

\section{Introduction}

Impagliazzo~\cite[Theorem~1]{Imp11} proved in 2011 that there is an oracle $O$ with $\mathrm{DistNP}^O\subseteq\mathrm{AvgP}^O$ and $\mathrm{UP}^O\cap\mathrm{coUP}^O\not\subseteq\mathrm{SIZE}^O(2^{n^{\alpha}})$ for some $\alpha>0$, so that the implication from average-case easiness of NP to $\mathrm{NP}\subseteq\mathrm{BPP}$ has no relativizing proof. Here $\mathrm{DistNP}\subseteq\mathrm{AvgP}$ says that every NP problem, under every polynomial-time samplable distribution on its inputs, is solved by an algorithm whose running time is polynomial on average; $\mathrm{UP}\cap\mathrm{coUP}$ is the class of NP languages whose members and non-members both have unique witnesses; $\mathrm{SIZE}(T)$ is the class of languages decided by circuits of size $T(n)$; and BPP is the class of languages decided by randomized polynomial-time algorithms with bounded error. His oracle has the form $F+A$: a family $F$ of random permutations, and a helper $A$ that answers questions about nondeterministic computations with oracle $F+A$ but refuses to answer when the answer depends on $F$ inside a nested family of random hidden sets. Aaronson and Wigderson~\cite{AW09} showed that the non-relativizing results proved by arithmetization that they treat still hold when the simulating machine may also query a low-degree extension of the oracle, and called such results algebrizing; Aydınlıoğlu and Bach~\cite{AB18} reformulated this as relativization with respect to \emph{affine oracles}, the characteristic-2 multilinear extensions of languages. One of the open problems of~\cite[Section~6]{Imp11} is whether algebrizing techniques can be shown unable to prove worst-case to average-case hardness conversions for NP. This note applies the affine extension to oracles of Impagliazzo's kind, asks what the result looks like to a polynomial-size circuit, and answers that it contains a pseudorandom generator, for a class of helpers given by the hypothesis (H) of Theorem~\ref{thm:main}. In particular, with probability $1$, one-way functions exist relative to the affine extension of his oracle (Corollaries~\ref{cor:owf} and~\ref{cor:imp}). Relative to his oracle $O$ itself, NP is easy on average; the generator $G_N$ below is computed with queries to the extension over the field with $2^{6N}$ elements, so the theorem says that adding the extension makes a pseudorandom generator available that circuits with the same access cannot break. The open problem itself is not settled here.

\paragraph{Setting.} Logarithms are to base~2, $\ell(n):=\lceil\log n\rceil$, and $[N]:=\{1,\dots,N\}$. The bits of an $n$-bit string are indexed $0,\dots,n-1$. A function $K$ from the positive integers to the positive integers is \emph{superpolynomial} if for every real $c>0$ there is $N_c$ with $K(N)\ge N^c$ for every $N\ge N_c$.

\emph{The permutations.} On a probability space, $F=(F_n)_{n\ge1}$ is a family of independent random permutations, $F_n$ uniformly distributed over the permutations of $\bits^n$.

\emph{The oracle.} A random language $O'$ on the same probability space is given by functions $O'_m:\bits^m\to\bits$, $m\ge1$. The map $n\mapsto n+\ell(n)$ is strictly increasing, so a string of length $n+\ell(n)+1$ that starts with $0$ has a unique form $0qz$ with $q\in\bits^n$ and $z\in\bits^{\ell(n)}$; such a string is a \emph{permutation string of block $n$}, and $z$ is read as an integer in binary (the empty string, which occurs for $n=1$, as $0$). Every other string is a \emph{helper string}.

\emph{The extension.} For $k\ge1$ let $\Fk:=\Ft[\xi]/(p_k(\xi))$, with $(p_k)_{k\ge1}$ a fixed family of irreducible polynomials over $\Ft$, $p_k$ of degree $k$, computable from $1^k$ in time polynomial in $k$, as in~\cite[Section~2.16]{AB18} (the proofs below hold for every choice of irreducible polynomials); an element is written by its $k$ coefficient bits, and $\bit_z(a)$ is the coefficient of $\xi^z$ in $a$. For $m\ge1$ the polynomial
\[
\hO'_m(Y_1,\dots,Y_m):=\sum_{b\in\bits^m}O'_m(b)\,\chi_b(Y),\qquad \chi_b(Y):=\prod_{i=1}^m(1+Y_i+b_i),
\]
is the polynomial over $\Ft$ of degree at most $1$ in each variable that agrees with $O'_m$ on $\bits^m$. Following~\cite[Section~2.17]{AB18}, the \emph{affine extension} $\tO'$ of $O'$ is the language that on the code $\langle m,k,y,z\rangle$ of integers $m,k\ge1$, a point $y\in\Fk^m$ and an index $0\le z<k$ returns $\bit_z(\hO'_m(y))$, and returns $0$ on strings that are not codes. For definiteness $\langle m,k,y,z\rangle:=1^m0\,1^k0\,1^z0\,y$, where $y$ is written by its $mk$ bits; the proofs of Theorems~\ref{thm:main} and~\ref{thm:gen} use, of this encoding, only that it is injective and that a code of $(m,k,y,z)$ has length at least $m$; the statements that $G_N$ is computed in polynomial time use the encoding as displayed. At $k=1$ the queries $\langle m,1,y,0\rangle$ return $O'(y)$.

\emph{The generator.} For $N\ge1$ put $m:=N+\ell(N)+1$ (the length of the permutation strings of block $N$), $k:=6N$ and $n':=mk$. For $q\in\bits^{N-1}$ and $j\in[N]$ let $e(q,j)\in\bits^{n'}$ be $q$, followed by the $N$-bit binary form of $j-1$, followed by $n'-(2N-1)$ zeros, and let $y(q,j)\in\Fk^m$ be the $n'$-bit string $F_{n'}(e(q,j))$ cut into $m$ consecutive blocks of $k$ bits. Then
\[
G_N:\bits^{N-1}\to\bits^N,\qquad G_N(q):=\bigl(\bit_0\,\hO'_m(y(q,1)),\ \dots,\ \bit_0\,\hO'_m(y(q,N))\bigr).
\]
Each bit of $y(q,j)$ is the answer to a query $\langle m'',1,0\,e(q,j)\,z,0\rangle$ with $m''=n'+\ell(n')+1$, and $G_N(q)_j$ is the answer to $\langle m,k,y(q,j),0\rangle$, so $G_N(q)$ is computed from $q$ in time polynomial in $N$ with oracle $\tO'$. In words: the seed $q$ and the index $j$ are sent through the permutation $F_{n'}$, the result is read as a point of $\Fk^m$, and output bit $j$ is the low bit of the extension of $O'_m$ at that point. For example, at $N=2$ we have $\ell(2)=1$, $m=4$, $k=12$ and $n'=48$; for $q\in\bits^1$, $e(q,j)$ is $q$, then the $2$-bit form of $j-1$, then $45$ zeros; $y(q,j)$ is $F_{48}(e(q,j))$ cut into four elements of $\mathbb{F}_{2^{12}}$; and $G_2(q)=\bigl(\bit_0\,\hO'_4(y(q,1)),\bit_0\,\hO'_4(y(q,2))\bigr)$.

\emph{Circuits.} An \emph{oracle circuit} with $N$ inputs has input nodes, the constants $0$ and $1$, Boolean gates of fan-in at most $2$, and oracle gates; an oracle gate has an ordered list of at least one input wire and outputs $\tO'(x)$ for the string $x$ carried by these wires. Its \emph{size} is the number of its Boolean and oracle gates plus the total number of wires entering oracle gates. The \emph{advantage} of a circuit $C$ with one output against $G_N$ is
\[
\bigl|\Pr_q[C(G_N(q))=1]-\Pr_v[C(v)=1]\bigr|,
\]
with $q$ uniform in $\bits^{N-1}$ and $v$ uniform in $\bits^N$; the oracle is the same in both probabilities.

\begin{theorem}\label{thm:main}
Let $O'$ be a random language, on the probability space of $F$, that satisfies the following two hypotheses.
\begin{itemize}
\item[\textup{(P)}] For every permutation string $0qz$ of block $n$, $O'(0qz)$ is bit $z$ of $F_n(q)$ if $z<n$, and $0$ if $z\ge n$.
\item[\textup{(H)}] For every polynomial $t$ there are a superpolynomial function $K_t$ and an integer $N_t$ such that for every $N\ge N_t$ there are a random set $D_N\subseteq\bits^N$ and a random object $\Xi_N$ on the same probability space with:
\begin{itemize}
\item[\textup{(H1)}] $D_N$ has exactly $K_t(N)$ elements with probability $1$, and the pair $(D_N,F_N)$ is independent of the family $(F_n)_{n\ne N}$;
\item[\textup{(H2)}] each of the following is a function of $\Xi_N$: the set $D_N$; every $F_n$ with $n\ne N$; the restriction of $F_N$ to $\bits^N\setminus D_N$; and the value $O'(x)$ of every string $x$ of length at most $t(N)$ that is not a permutation string of block $N$;
\item[\textup{(H3)}] conditioned on $\Xi_N$, the restriction $F_N|_{D_N}$ is uniformly distributed over the bijections from $D_N$ onto $\bits^N\setminus F_N(\bits^N\setminus D_N)$.
\end{itemize}
\end{itemize}
Then with probability $1$ the following holds: for every polynomial $s$ and every integer $d\ge1$ there is $N_1$ such that for every $N\ge N_1$, every oracle circuit with $N$ inputs and size at most $s(N)$ has advantage at most $N^{-d}$ against $G_N$.
\end{theorem}

\paragraph{The hypotheses.} On helper strings $O'$ is otherwise arbitrary: it may depend on $F$ and on further randomness in every way that (H) allows. In words, (H) says that on the strings of length at most $t(N)$, other than the permutation strings of block $N$, the oracle is a function of everything except a rearrangement of $F_N$ on a hidden set of superpolynomial size, and that this rearrangement is uniformly random given everything else.

\paragraph{Scope.} The circuits are non-uniform, have gates for the extension $\tO'$ at every field size $2^{k}$, and may be chosen after the oracle is drawn. The statement is asymptotic: $N_1$ depends on $s$, on $d$ and on the outcome of the random choices, and nothing is claimed at a fixed $N$. The bound is an upper bound $N^{-d}$ on the advantage for each fixed $d$. The theorem concerns the characteristic-2 extension of oracles that satisfy (P) and (H). It does not decide whether some other oracle has $\mathrm{DistNP}\subseteq\mathrm{AvgP}$ relative to its affine extension, and it does not treat extensions over fields of odd characteristic.

\begin{corollary}\label{cor:owf}
Under the hypotheses of Theorem~\ref{thm:main}, with probability $1$ the following holds: for every polynomial $s$ and every integer $d\ge1$ there is $N_1$ such that for every $N\ge N_1$ and every oracle circuit $\mathcal{I}$ with $N$ inputs, $N-1$ outputs and size at most $s(N)$,
\[
\Pr_q\bigl[G_N(\mathcal{I}(G_N(q)))=G_N(q)\bigr]\le 2N^{-d},\qquad q\text{ uniform in }\bits^{N-1}.
\]
\end{corollary}

So, under the same hypotheses and with probability $1$, relative to $\tO'$ the polynomial-time computable family $(G_N)$ is a pseudorandom generator with one bit of stretch and a one-way function against polynomial-size oracle circuits with gates for $\tO'$ at every field size: for each polynomial bound on the size and each $d$, at all but finitely many lengths.

\begin{corollary}\label{cor:imp}
The oracle $O$ of Appendix~\ref{sec:imp}, which is Impagliazzo's oracle~\cite[Section~4]{Imp11} with its rounding and encodings fixed, satisfies \emph{(P)} and \emph{(H)}, with $K_t(N)\ge2^{\sqrt N}$ for every $N\ge N_t$. Hence the conclusions of Theorem~\ref{thm:main} and Corollary~\ref{cor:owf} hold for its affine extension $\tO$.
\end{corollary}

\paragraph{The general form.} The second theorem replaces the permutations by tables and the uniform rearrangement by an exchangeable one. Fix a function $o$ from the positive integers to the positive integers with $n\le o(n)\le2n$ for every $n$, such that $n\mapsto n+\ell(o(n))$ is strictly increasing. On a probability space let $T=(T_n)_{n\ge1}$ be random functions $T_n:\bits^n\to\bits^{o(n)}$; no independence among them is assumed. A string of length $n+\ell(o(n))+1$ that starts with $0$ has a unique form $0qz$ with $q\in\bits^n$ and $z\in\bits^{\ell(o(n))}$; such a string is a \emph{table string of block $n$}, and $z$ is read as an integer in binary (the empty string as $0$). A random language $O'$ on the same space has the affine extension $\tO'$ defined above. Fix a function $k$ from the positive integers to the positive integers, chosen before the random choices. For $N\ge1$ put $m:=N+\ell(o(N))+1$ (the length of the table strings of block $N$), $k:=k(N)$ and $n':=mk$. For every $N$ with $n'\ge2N-1$, in particular for every $N$ with $k(N)\ge2$, let $e(q,j)\in\bits^{n'}$ be as above, let $y(q,j)\in\Fk^m$ be the last $n'$ bits of $T_{n'}(e(q,j))$ cut into $m$ consecutive blocks of $k$ bits, and put
\[
G_N(q)_j:=\bit_0\,\hO'_m(y(q,j))\qquad(q\in\bits^{N-1},\ j\in[N]).
\]
For $T=F$, $o(n)=n$ and $k(N)=6N$ the table strings are the permutation strings and $G_N$ is the generator defined above. Circuits and advantage are as above. The \emph{total variation distance} of two distributions $P,Q$ on a finite set is $\max_A|P(A)-Q(A)|$ over all subsets $A$.

\begin{theorem}\label{thm:gen}
Let $O'$ be a random language on the probability space of $T$, and let $k(N)\ge N+(3+\alpha)\log N$ for a fixed real $\alpha>0$ and all sufficiently large $N$. Suppose that the following hypotheses hold.
\begin{itemize}
\item[\textup{(P*)}] For every table string $0qz$ of block $n$, $O'(0qz)$ is bit $z$ of $T_n(q)$ if $z<o(n)$, and $0$ if $z\ge o(n)$.
\item[\textup{(H*)}] For every polynomial $t$ there are a superpolynomial function $K_t$ and an integer $N_t$ such that for every $N\ge N_t$ there are a random set $D_N\subseteq\bits^N$ and a random object $\Xi_N$ on the same probability space with:
\begin{itemize}
\item[\textup{(H1*)}] $D_N$ has exactly $K_t(N)$ elements with probability $1$;
\item[\textup{(H2*)}] each of the following is a function of $\Xi_N$: the set $D_N$; every $T_n$ with $n\ne N$; the restriction of $T_N$ to $\bits^N\setminus D_N$; and the value $O'(x)$ of every string $x$ of length at most $t(N)$ that is not a table string of block $N$;
\item[\textup{(H3*)}] conditioned on $\Xi_N$, the restriction $T_N|_{D_N}$ is injective with probability $1$, and for every permutation $\sigma$ of the set $D_N$ that $\Xi_N$ determines, $T_N|_{D_N}\circ\sigma$ has the same conditional distribution given $\Xi_N$ as $T_N|_{D_N}$.
\end{itemize}
\item[\textup{(Pt)}] For every polynomial $t$, with $N_t$ and $D_N$ as in \textup{(H*)}, there are reals $\vartheta_{t,N}\ge0$ with $\sum_{N\ge N_t}\vartheta_{t,N}<\infty$ such that for every $N\ge N_t$ with $n'\ge2N-1$, with probability $1$ the conditional distribution of the family $(y(q,j))_{q\in\bits^{N-1},\,j\in[N]}$ given $(D_N,T_N)$ is within total variation distance $\vartheta_{t,N}$ of the distribution of $N2^{N-1}$ independent uniformly distributed points of $\Fk^m$.
\end{itemize}
Then with probability $1$ the following holds: for every polynomial $s$ and every integer $d\ge1$ there is $N_1$ such that for every $N\ge N_1$, $G_N$ is defined and every oracle circuit with $N$ inputs and size at most $s(N)$ has advantage at most $N^{-d}$ against $G_N$.
\end{theorem}

In words, (H*) asks that, on the strings of length at most $t(N)$ other than the table strings of block $N$, the oracle is a function of an object $\Xi_N$ that determines everything except $T_N$ on a hidden set of superpolynomial size, and that, given $\Xi_N$, $T_N$ is injective on the hidden set and its arrangement there is exchangeable; (Pt) asks that the points of the generator are close to independent uniform points even given $T_N$ and the hidden set $D_N$ of (H*). Theorem~\ref{thm:gen} contains Theorem~\ref{thm:main} (Remark~\ref{rem:contains}).

\begin{corollary}\label{cor:sec5}
Let $O_5$ be the oracle of Appendix~\ref{sec:imp5}, which is Impagliazzo's injection oracle~\cite[Section~5]{Imp11} with the reading of its restrictions, its rounding and its encodings fixed there; its tables are one-to-one maps $F_n:\bits^n\to\bits^{n+1}$, so $o(n)=n+1$. For every function $k$ with $k(N)\ge N+(3+\alpha)\log N$ for a fixed real $\alpha>0$ and all sufficiently large $N$, the oracle $O_5$ satisfies \emph{(P*)}, \emph{(H*)} and \emph{(Pt)}, with $K_t(N)\ge2^{\sqrt N}$ for every $N\ge N_t$. Hence the conclusion of Theorem~\ref{thm:gen} holds for its affine extension $\tO_5$. For $k(N)=6N$, $G_N(q)$ is computed from $q$ in time polynomial in $N$ with oracle $\tO_5$.
\end{corollary}

Appendix~\ref{sec:imp5} states which reading of Impagliazzo's restrictions and which range sets are used, and why.

\paragraph{Scope of Theorem~\ref{thm:gen}.} Theorem~\ref{thm:gen} is of the same kind as Theorem~\ref{thm:main}: asymptotic, for non-uniform circuits with gates for $\tO'$ at every field size that may be chosen after the random choices, and for the characteristic-2 extension only; extensions over fields of odd characteristic are not treated. In the proof, the bound on $k(N)$ is used only to ensure that $G_N$ is defined and in Lemma~\ref{lem:indgen}, where it serves to make $\sum_NN^22^{N-k(N)}$ finite; the note does not decide for which smaller extension degrees with $k(N)/\log N\to\infty$ the conclusion holds under (P*), (H*) and (Pt). At every $N$ with $n'\ge2N-1$, $G_N$ is computed from $q$ in time polynomial in $N$ with oracle $\tO'$ when $o$ and $k$ are computable in polynomial time and $k(N)$ is at most a polynomial in $N$: each bit of $y(q,j)$ is the answer to a query $\langle m'',1,0\,e(q,j)\,z,0\rangle$ with $m''=n'+\ell(o(n'))+1$ and $z$ one of the last $n'$ indices $o(n')-n',\dots,o(n')-1$.

\paragraph{Idea of the proof.} (The terms are defined in Sections~\ref{sec:linear}--\ref{sec:dense}.) Conditioned on $\Xi_N$, the answer of $\tO'$ to every fixed query string of length at most $s(N)$, and every output bit of $G_N$, is an $\Ft$-affine function of the truth table of the hidden bijection $F_N|_{D_N}$. Pairing the points of $D_N$ and revealing the unordered pair of images of each pair turns that bijection into a uniformly random vector $\tau$ of swap bits, in which all these functions stay affine. The linear forms of the generator are values of fixed polynomials at random points of $\Fk^m$, and a small-bias bound shows that, for each fixed polynomial bound $H$ on the number of them, with probability at least $1-2^{-N}$ for all sufficiently large $N$ (above a bound that depends on $H$), every nonempty set of at most $H(N)$ of them has a nonzero sum. A circuit is then, for each input, an adaptive affine decision tree in $\tau$: the query it asks next depends on the earlier answers, and each answer is affine in $\tau$. If a circuit distinguished on a set of $\tau$ of density $2^{-\Delta}$, that set would split into pieces that are dense modulo a subspace of low dimension, and on each piece a comparison of transcripts bounds the advantage; taking $\Delta$ above the logarithm of the number of circuits allows a union bound over all circuits. Section~\ref{sec:linear} sets up the affine representation, Section~\ref{sec:forms} proves the small-bias bound, Section~\ref{sec:dense} gives the decomposition and the lemma on dense pieces (proved in Appendix~\ref{app:dense}), Section~\ref{sec:proof} combines them, and Appendix~\ref{sec:imp} proves Corollary~\ref{cor:imp}. For Theorem~\ref{thm:gen} (Appendix~\ref{app:gen}) the uniform rearrangement is replaced by an exchangeable one: the swaps of the pairs act freely on the injections with a given base and, by exchangeability, give them equal probability, so the swap vector is still uniform; the estimate of the distribution of the generator's points, which for Theorem~\ref{thm:main} comes from the independence of $F_{n'}$ from the hidden block, is replaced by (Pt); and the failure probability $2^{-N}$ of the small-bias step is replaced by the summable bound of Lemma~\ref{lem:indgen}. Appendix~\ref{sec:imp5} proves Corollary~\ref{cor:sec5}.

\paragraph{Credit and priority.} The oracles of Corollaries~\ref{cor:imp} and~\ref{cor:sec5} and the question about algebrizing techniques are Impagliazzo's~\cite[Sections~4--6]{Imp11}, and Lemmas~\ref{lem:local} and~\ref{lem:local5} are his Lemma~10 for the oracles as fixed here. The extension is the affine extension of~\cite[Section~2.17]{AB18}; \cite[Theorem~8.4]{AW09} assumes a one-way function that is secure against adversaries with the extension, and \cite[Theorem~3.3]{IKK09} assumes one relative to the oracle; neither constructs one. Presampling was introduced by Unruh~\cite{Unr07} (closeness form) and put in the form of a convex combination of bit-fixing sources by~\cite[Lemma~1]{CDGS18} and~\cite[Lemma~16]{CDG18}, reproved in~\cite[Theorem~3]{GLLZ21}, all for queries that read single table entries; splitting a source that depends on advice into dense pieces is this technique; the partition into dense pieces goes back to~\cite[Section~2.4]{GLMWZ16} in communication complexity, as~\cite{CDGS18} and~\cite{RSS26} note; a union over all advice strings after a tail bound for each one appears in~\cite[Theorem~14]{Imp11} and~\cite[Lemma~5.1]{GGKL21}. The maximal-codimension argument in Lemma~\ref{lem:decomp} is that of~\cite[Lemma~17]{RSS26} (2025), which produces one piece, and the reduction of a parity query against earlier ones follows~\cite[Section~2]{CMSS23}. To our knowledge, Theorems~\ref{thm:main} and~\ref{thm:gen} and Corollaries~\ref{cor:owf}, \ref{cor:imp} and~\ref{cor:sec5} have not been stated before.

\section{Preliminaries}\label{sec:prelim}

Vectors over $\Ft$ are multiplied by $\psi\cdot\beta:=\sum_i\psi_i\beta_i\in\Ft$. For a subspace $\Phi\subseteq\Ft^\nu$, vectors $\psi_1,\dots,\psi_r\in\Ft^\nu$ are \emph{independent modulo $\Phi$} if no sum of a nonempty subset of them lies in $\Phi$; then $\dim(\Phi+\spn\{\psi_1,\dots,\psi_r\})=\dim\Phi+r$. Put $\Phi^\perp:=\{\beta\in\Ft^\nu:\varphi\cdot\beta=0\text{ for every }\varphi\in\Phi\}$. A coset $E$ of $\Phi^\perp$ has $2^{\nu-\dim\Phi}$ elements, and for every $\varphi\in\Phi$ the value $\varphi\cdot\beta$ is the same for all $\beta\in E$. For an $N\times\nu$ matrix $\Lambda$ over $\Ft$ we write $\operatorname{rank}(\Lambda\bmod\Phi)=N$ if the rows of $\Lambda$ are independent modulo $\Phi$.

\begin{definition}\label{def:dense}
Let $0<\delta\le1$ and let $\Phi$ be a subspace of $\Ft^\nu$. A random variable $X$ with values in $\Ft^\nu$ is \emph{$\delta$-dense modulo $\Phi$} if for every $r\ge1$, all $\psi_1,\dots,\psi_r\in\Ft^\nu$ independent modulo $\Phi$ and every $a\in\Ft^r$,
\[
\Pr\bigl[\psi_i\cdot X=a_i\text{ for every }i\le r\bigr]\le2^{-(1-\delta)r}.
\]
\end{definition}
For a variable that is uniform on a coset of $\Phi^\perp$ the probability on the left is exactly $2^{-r}$; density allows each independent linear test to be biased by a factor of at most $2^{\delta}$ per test.

\begin{lemma}\label{lem:zeros}
Let $\mathbb{F}$ be a finite field and let $Q\in\mathbb{F}[Y_1,\dots,Y_r]$ be a nonzero polynomial of degree at most $1$ in each variable. For $y$ uniform in $\mathbb{F}^r$, $\Pr[Q(y)=0]\le r/|\mathbb{F}|$.
\end{lemma}

\begin{proof}
This is the case of~\cite[Lemma~1]{Sch80} with all degrees at most $1$; we include the short proof. By induction on $r$; for $r=0$ the polynomial is a nonzero constant. For $r\ge1$ write $Q=Y_rQ_1+Q_0$ with $Q_0,Q_1\in\mathbb{F}[Y_1,\dots,Y_{r-1}]$. If $Q_1=0$ then $Q=Q_0$ and the bound for $r-1$ variables applies. Otherwise $\Pr[Q_1(y_1,\dots,y_{r-1})=0]\le(r-1)/|\mathbb{F}|$ by induction, and for fixed $y_1,\dots,y_{r-1}$ with $Q_1\ne0$ there, exactly one value of $y_r$ gives $Q(y)=0$.
\end{proof}

We use the first Borel--Cantelli lemma: if events $E_N$ satisfy $\sum_N\Pr[E_N]<\infty$, then with probability $1$ only finitely many $E_N$ occur.

\section{Linearizing the hidden rearrangement}\label{sec:linear}

Sections~\ref{sec:linear}--\ref{sec:dense} use the following data. Fix integers $c,d\ge1$ and put $s:=s(N):=N^c+c$ and $t(N):=s(N)+3N$. Let $O'$ satisfy (P) and (H), apply (H) to this $t$, and let $N\ge N_t$. Write $D:=D_N$, $\Xi:=\Xi_N$, $K:=K_t(N)$, and $m,k,n'$ as in the definition of $G_N$; note that $m\le 2N+1\le t(N)$. Let
\[
R:=\bits^N\setminus F_N(\bits^N\setminus D),\qquad w:=F_N|_D:D\to R,
\]
and write $w_{q',z}$ for bit $z$ of $w(q')$. The set $R$ has $K$ elements and is a function of $\Xi$ by (H2), and by (H3), conditioned on $\Xi$, $w$ is uniform over the bijections $D\to R$. ``For all sufficiently large $N$'' means for all $N$ above a bound that depends only on $c$, $d$, the functions and integers that (H) supplies and, where applicable, the polynomial bound for $H$.

\begin{lemma}\label{lem:affine}
\begin{enumerate}[(a)]
\item For every string $x$ of length at most $s(N)$ there are $\omega_x\in\Ft$ and coefficients $\mu_x(q',z)\in\Ft$, $q'\in D$, $0\le z<N$, all functions of $(\Xi,x)$, with
\[
\tO'(x)=\omega_x+\sum_{q'\in D}\sum_{z<N}\mu_x(q',z)\,w_{q',z}.
\]
\item For every $q\in\bits^{N-1}$ and $j\in[N]$ there is $\Gamma(q,j)\in\Ft$, a function of $(\Xi,q,j)$, with
\begin{equation}\label{eq:gen-w}
G_N(q)_j=\Gamma(q,j)+\sum_{q'\in D}\sum_{z<N}w_{q',z}\,\bit_0\bigl(\chi_{0q'z}(y(q,j))\bigr),
\end{equation}
where $0q'z$ is the permutation string of block $N$ with $z$ written in $\ell(N)$ bits, and $y(q,j)$ is a function of $\Xi$.
\end{enumerate}
\end{lemma}

\begin{proof}
First consider $O'_m$. A string $b\in\bits^m$ that starts with $1$ is a helper string of length $m\le t(N)$, so $O'(b)$ is a function of $\Xi$ by (H2). A string $b=0q'z$ is a permutation string of block $N$; by (P), $O'(b)=0$ if $z\ge N$, $O'(b)$ is a bit of $F_N(q')$ and so a function of $\Xi$ if $q'\notin D$ by (H2), and $O'(b)=w_{q',z}$ if $q'\in D$ and $z<N$. Hence, for every extension degree $k'$ (field size $2^{k'}$) and every $y\in\mathbb{F}_{2^{k'}}^m$,
\begin{equation}\label{eq:ext}
\hO'_m(y)=\Gamma_0(y)+\sum_{q'\in D}\sum_{z<N}w_{q',z}\,\chi_{0q'z}(y),
\end{equation}
where $\Gamma_0(y)$ is a function of $(\Xi,y)$.

(a) If $x$ is not a code, $\tO'(x)=0$. Otherwise $x=\langle m',k',y,z'\rangle$ with $m'\le|x|\le s(N)\le t(N)$, and $\tO'(x)=\bit_{z'}(\hO'_{m'}(y))$ is a function of $O'_{m'}$ and $x$. If $m'\ne m$, no string of length $m'$ is a permutation string of block $N$, so $O'_{m'}$ is a function of $\Xi$ by (H2), and we take all $\mu_x(q',z):=0$. If $m'=m$, apply the $\Ft$-linear map $\bit_{z'}$ to~\eqref{eq:ext}.

(b) Since $n'=mk>N$, the permutation $F_{n'}$ and with it every $y(q,j)$ is a function of $\Xi$ by (H2). Apply $\bit_0$ to~\eqref{eq:ext} at extension degree $k$ (field size $2^k$) and $y=y(q,j)$.
\end{proof}

\paragraph{The pair trick.} List the elements of $D$ in lexicographic order, put $\nu:=\lfloor K/2\rfloor$, and for $i\in[\nu]$ let $d_i$ and $d'_i$ be the elements in positions $2i-1$ and $2i$ of the list; if $K$ is odd, the last element $d_*$ of the list is unpaired. For a bijection $w:D\to R$ and $i\in[\nu]$ let $\lo_i$ and $\hi_i$ be the lexicographically smaller and larger of $w(d_i),w(d'_i)$, let $\theta_i:=\lo_i+\hi_i\in\Ft^N$, which is nonzero, with bits $\theta_{i,z}$, $0\le z<N$, and let $\tau_i:=1$ if $w(d_i)=\hi_i$ and $\tau_i:=0$ otherwise. The \emph{base} of $w$ consists of the pairs $(\lo_i,\hi_i)$, $i\in[\nu]$, and of $w(d_*)$ if $K$ is odd; the \emph{swap vector} of $w$ is $\tau=(\tau_i)_{i\in[\nu]}\in\Ft^\nu$. Then
\begin{equation}\label{eq:pair}
w(d_i)=\lo_i+\tau_i\theta_i,\qquad w(d'_i)=\hi_i+\tau_i\theta_i\qquad(i\in[\nu]).
\end{equation}

\begin{lemma}\label{lem:pair}
Conditioned on $\Xi$ and on the base of $w=F_N|_D$, the swap vector $\tau$ is uniformly distributed on $\Ft^\nu$.
\end{lemma}

\begin{proof}
Fix a value of $\Xi$; it fixes $D$ and $R$. By~\eqref{eq:pair}, a bijection is determined by its base and its swap vector, and every base that occurs can be combined with every $\tau\in\Ft^\nu$: exchanging the values at $d_i$ and $d'_i$ for the indices $i$ in a chosen set gives a bijection with the same base. So $w\mapsto(\text{base},\tau)$ is a bijection from the bijections $D\to R$ onto the product of the set of bases with $\Ft^\nu$. Since $w$ is uniform given $\Xi$ by (H3), $\tau$ is uniform given $\Xi$ and the base.
\end{proof}

For example, if $K=4$ and $D=\{d_1,d'_1,d_2,d'_2\}$, then $\nu=2$, a base is two unordered pairs of images, and the four bijections with this base are given by the four swap vectors $\tau\in\Ft^2$.

\paragraph{Consequences, for a fixed value of $\Xi$ and of the base.} By~\eqref{eq:pair}, bit $z$ of $w(d_i)$ is $w_{d_i,z}=\lo_{i,z}+\tau_i\theta_{i,z}$ and bit $z$ of $w(d'_i)$ is $w_{d'_i,z}=\hi_{i,z}+\tau_i\theta_{i,z}$, where $\lo_{i,z}$ and $\hi_{i,z}$ are the bits of $\lo_i$ and $\hi_i$; so each $w_{q',z}$ is an affine function of $\tau$. Substituting this into~\eqref{eq:gen-w} at $y=y(q,j)$, for each $i\in[\nu]$ the terms of $q'=d_i$ and $q'=d'_i$ contribute $\sum_{z<N}\theta_{i,z}\bigl(\bit_0\chi_{0d_iz}(y)+\bit_0\chi_{0d'_iz}(y)\bigr)$ to the coefficient of $\tau_i$, and the rest of the sum (the parts with the bits $\lo_{i,z}$ and $\hi_{i,z}$, and the term of $d_*$ if $K$ is odd) is a constant. Hence
\begin{equation}\label{eq:gen}
G_N(q)=\kappa(q)+\Lambda_q\tau\qquad(q\in\bits^{N-1}),
\end{equation}
where $\kappa(q)\in\Ft^N$ is a function of $\Xi$, the base and $q$, and $\Lambda_q$ is the $N\times\nu$ matrix over $\Ft$ whose row $j$ is
\begin{equation}\label{eq:lambda}
\lambda_{q,j}:=\bigl(\bit_0P_i(y(q,j))\bigr)_{i\in[\nu]},\qquad P_i(Y):=\sum_{z<N}\theta_{i,z}\bigl(\chi_{0d_iz}(Y)+\chi_{0d'_iz}(Y)\bigr)\in\Ft[Y_1,\dots,Y_m].
\end{equation}
The polynomials $P_i$ are functions of $D$ and of the base, and the vectors $\lambda_{q,j}$ are functions of $\Xi$ and the base.

In the same way, by Lemma~\ref{lem:affine}(a) and~\eqref{eq:pair}, for every string $x$ of length at most $s(N)$ there are $\mu\in\Ft^\nu$ and $\omega\in\Ft$, functions of $\Xi$, the base and $x$, with $\tO'(x)=\mu\cdot\tau+\omega$. We call a pair $(\mu,\omega)$ an \emph{affine query} and $\mu\cdot\tau+\omega$ its answer.

\paragraph{Circuits as decision trees.} Let $C$ be an oracle circuit with $N$ inputs, one output and size at most $s$, and let $g_1,\dots,g_L$ be its oracle gates in a topological order; $L\le s$, and every oracle gate has at most $s$ input wires. On input $v\in\bits^N$, the string entering $g_l$ is determined by $v$ and the outputs $a_1,\dots,a_{l-1}$ of the earlier oracle gates, so the affine query $(\mu_l,\omega_l)$ that gives the output of $g_l$ is a function of $(v,a_1,\dots,a_{l-1})$, and the output of $C$ is a function of $(v,a_1,\dots,a_L)$. For every $\beta\in\Ft^\nu$ let $C_\beta(v)$ be the output obtained when each $g_l$ outputs $a_l=\mu_l\cdot\beta+\omega_l$; so $C_\tau(v)$ is the output of $C$ on $v$ with the oracle $\tO'$. Put
\begin{equation}\label{eq:Z}
Z_C(\beta):=\E_q\,C_\beta\bigl(\kappa(q)+\Lambda_q\beta\bigr)-\E_v\,C_\beta(v)\qquad(\beta\in\Ft^\nu),
\end{equation}
with $q$ uniform in $\bits^{N-1}$ and $v$ uniform in $\bits^N$. By~\eqref{eq:gen}, the advantage of $C$ against $G_N$ is $|Z_C(\tau)|$.

\section{The generator's linear forms}\label{sec:forms}

\begin{lemma}[Small bias]\label{lem:bias}
Fix $D$ and the base. For every nonzero $\beta\in\Ft^\nu$ put $P_\beta:=\sum_{i\in[\nu]}\beta_iP_i$. Then for $y$ uniform in $\Fk^m$,
\[
\bigl|\E\,(-1)^{\bit_0(P_\beta(y))}\bigr|\le\zeta:=\frac{m-1}{2^k}.
\]
\end{lemma}

\begin{proof}
The polynomials $\chi_b$, $b\in\bits^m$, are a basis of the polynomials over $\Ft$ of degree at most $1$ in each variable, since $\chi_b$ takes the value $1$ at $b$ and $0$ at the other points of $\bits^m$. The strings $0d_iz$ and $0d'_iz$, $i\in[\nu]$, $z<N$, are pairwise distinct, and the coefficient of $P_\beta$ on $\chi_{0d_iz}$ is $\beta_i\theta_{i,z}$, which is nonzero for some $(i,z)$ because $\beta\ne0$ and every $\theta_i\ne0$. So $P_\beta\ne0$. Also $P_\beta\ne1$: the constant $1$ equals $\sum_b\chi_b$ and has a nonzero coefficient on strings that start with $1$, where $P_\beta$ has none. So $P_\beta$ is not constant, and there is a variable, say $Y_1$, with $P_\beta=Y_1P'+P''$, where $P',P''\in\Ft[Y_2,\dots,Y_m]$ have degree at most $1$ in each variable and $P'\ne0$. For fixed $y_2,\dots,y_m$ with $P'(y_2,\dots,y_m)\ne0$ the map $y_1\mapsto P_\beta(y)$ is a bijection of $\Fk$, so $P_\beta(y)$ is uniform in $\Fk$ and $\bit_0(P_\beta(y))$ is a uniform bit, because $\bit_0:\Fk\to\Ft$ is $\Ft$-linear and onto; these $y_2,\dots,y_m$ contribute $0$ to the expectation. By Lemma~\ref{lem:zeros}, $\Pr[P'(y_2,\dots,y_m)=0]\le(m-1)/2^k$.
\end{proof}

Let $M:=N2^{N-1}$, the number of pairs $(q,j)\in\bits^{N-1}\times[N]$. For a real $H\ge1$ let $\IND_H$ be the event that for every nonempty set $I$ of at most $H$ pairs $(q,j)$,
\[
\sum_{(q,j)\in I}\lambda_{q,j}\ne0 .
\]
By~\eqref{eq:lambda}, $\IND_H$ is a function of $\Xi$ and the base.

\begin{lemma}\label{lem:ind}
Let $H=H(N)\ge1$ be bounded by a polynomial in $N$. Then $\Pr[\IND_H\text{ fails}]\le2^{-N}$ for all $N$ above a bound that depends on the polynomial bound for $H$ (and on $K$); the proof gives no bound uniform over all polynomial bounds.
\end{lemma}

\begin{proof}
Since $n'>N$, (H1) shows that $F_{n'}$ is independent of $(D,F_N)$. Condition on $(D,F_N)$; this fixes the base and the polynomials $P_i$, and $F_{n'}$ is still a uniform permutation. The strings $e(q,j)$ are pairwise distinct, so the family $(y(q,j))_{(q,j)}$ is a uniformly random injective map from an index set of size $M$ into $\Fk^m$, identified with $\bits^{n'}$. A family $(y^*(q,j))$ of independent uniform points of $\Fk^m$, conditioned on having no two equal points, has that distribution, and two of its points coincide with probability at most $\binom M2 2^{-n'}$; so the total variation distance between the two families is at most $\binom M22^{-n'}$.

For independent uniform points, a set $I$ of $h\ge1$ pairs, and $\lambda(y):=(\bit_0P_i(y))_{i\in[\nu]}$ (so that $\lambda_{q,j}=\lambda(y(q,j))$), we have $\beta\cdot\lambda(y)=\bit_0(P_\beta(y))$ for $\beta\in\Ft^\nu$ (with $P_0:=0$), and so by Lemma~\ref{lem:bias}, applied to the $2^\nu-1$ nonzero $\beta$,
\[
\Pr\Bigl[\sum_{(q,j)\in I}\lambda(y^*(q,j))=0\Bigr]=2^{-\nu}\sum_{\beta\in\Ft^\nu}\ \prod_{(q,j)\in I}\E\,(-1)^{\bit_0(P_\beta(y^*(q,j)))}\le2^{-\nu}+\zeta^h .
\]
The equality is the Fourier expansion of the indicator of the zero vector of $\Ft^\nu$, together with the independence of the points $y^*(q,j)$; the term $\beta=0$ equals $2^{-\nu}$, and each of the other $2^\nu-1$ terms is at most $\zeta^h$ in absolute value. There are at most $M^h$ sets $I$ with $h$ elements. Hence
\begin{equation}\label{eq:indbound}
\Pr[\IND_H\text{ fails}]\le\binom M22^{-mk}+H\,M^H2^{-\nu}+\sum_{h\ge1}(M\zeta)^h .
\end{equation}
The extension degree $k$ enters through the first and the last term. As $m-1=N+\ell(N)\le2N$ and $k=6N\ge2N+2\log N+3$, we get $M\zeta\le N2^{N-1}\cdot2N\cdot2^{-k}\le2^{-N-3}$, so the last sum is at most $2^{-N-2}$; and $mk\ge(N+1)(2N+3)\ge3N+2\log N-1$ gives $\binom M22^{-mk}\le N^22^{2N-3-mk}\le2^{-N-2}$ for every $N\ge1$. Finally $\log(HM^H)$ is bounded by a polynomial in $N$, while $\nu=\lfloor K/2\rfloor$ is superpolynomial, so $HM^H2^{-\nu}\le2^{-N-2}$ for all sufficiently large $N$.
\end{proof}

\begin{corollary}\label{cor:bad}
Fix $\Xi$ and the base such that $\IND_H$ holds. For every subspace $V\subseteq\Ft^\nu$ with $(\dim V+1)N\le H$, at most $\dim V$ seeds $q\in\bits^{N-1}$ satisfy $\operatorname{rank}(\Lambda_q\bmod V)<N$.
\end{corollary}

\begin{proof}
Let $u:=\dim V$ and suppose $q_1,\dots,q_{u+1}$ are distinct seeds with $\operatorname{rank}(\Lambda_{q_l}\bmod V)<N$. For each $l$ there is a nonempty $J_l\subseteq[N]$ with $\sum_{j\in J_l}\lambda_{q_l,j}\in V$. These $u+1$ vectors of $V$ are linearly dependent, so the sum over a nonempty set $S$ of indices $l$ is zero. Then $I:=\{(q_l,j):l\in S,\ j\in J_l\}$ is nonempty, has at most $(u+1)N\le H$ elements, and $\sum_{(q,j)\in I}\lambda_{q,j}=0$, contradicting $\IND_H$.
\end{proof}

\section{Dense sets and adaptive affine queries}\label{sec:dense}

\begin{lemma}[Decomposition]\label{lem:decomp}
Let $B\subseteq\Ft^\nu$ with $|B|\ge2^{\nu-\Delta}$ for a real $\Delta\ge0$, and let $0<\delta\le1$ and $0<\gamma<1$. Then $B$ is a disjoint union $B_0\cup B_1\cup\dots\cup B_p$ with $p\ge1$ and $|B_0|<\gamma|B|$, such that for each $i\in[p]$ there is a subspace $\Phi_i\subseteq\Ft^\nu$ with
\[
\dim\Phi_i<\frac{\Delta+\log(1/\gamma)}{\delta},
\]
the set $B_i$ is nonempty and contained in a coset of $\Phi_i^\perp$, and the uniform distribution on $B_i$ is $\delta$-dense modulo $\Phi_i$.
\end{lemma}

The idea is greedy: repeatedly choose a subspace $\Phi$ of the largest dimension such that some coset $E$ of $\Phi^\perp$ carries more than the fraction $2^{-(1-\delta)\dim\Phi}$ of what remains of $B$ (if there is none, $\Phi=\{0\}$ and $E$ is the whole space), and cut off the part of the remainder that lies in $E$. Maximality of $\dim\Phi$ makes each piece dense, and the mass condition bounds $\dim\Phi$.

\begin{proof}
Start with $B':=B$ and repeat the following step while $|B'|\ge\gamma|B|$. Let $X'$ be uniform on $B'$. Call a pair $(\Phi,E)$ of a subspace $\Phi$ and a coset $E$ of $\Phi^\perp$ \emph{admissible} if $\dim\Phi=0$, or $\Pr[X'\in E]>2^{-(1-\delta)\dim\Phi}$. The pair $(\{0\},\Ft^\nu)$ is admissible; choose an admissible pair $(\Phi,E)$ with $r:=\dim\Phi$ largest, put the next piece $B_i:=B'\cap E$ and $\Phi_i:=\Phi$, and remove $B_i$ from $B'$. The piece is nonempty, so the process ends, and at least one step is made because $\gamma<1$; the final $B'$ is $B_0$.

\emph{Density.} Let $X_i$ be uniform on $B_i$ and suppose $\psi_1,\dots,\psi_{r'}$, $r'\ge1$, are independent modulo $\Phi$ and $\Pr[\psi_l\cdot X_i=a_l\text{ for every }l]>2^{-(1-\delta)r'}$. Then $\Phi^+:=\Phi+\spn\{\psi_l\}$ has dimension $r+r'$, the set $E^+:=\{\beta\in E:\psi_l\cdot\beta=a_l\text{ for every }l\}$ is a coset of $(\Phi^+)^\perp$, and
\[
\Pr[X'\in E^+]=\Pr[X'\in E]\cdot\Pr[\psi_l\cdot X_i=a_l\text{ for every }l]>2^{-(1-\delta)(r+r')},
\]
because $\Pr[X'\in E]\ge2^{-(1-\delta)r}$ also when $r=0$. This contradicts the choice of $r$.

\emph{Dimension.} If $r\ge1$ then $|B_i|>2^{-(1-\delta)r}|B'|\ge2^{-(1-\delta)r}\gamma2^{\nu-\Delta}$, while $|B_i|\le|E|=2^{\nu-r}$; so $\delta r<\Delta+\log(1/\gamma)$. If $r=0$ the bound holds because $\Delta\ge0$ and $\log(1/\gamma)>0$.
\end{proof}

The next lemma is stated for fixed values of $\Xi$ and the base, and for a circuit $C$ with $N$ inputs, one output and size at most $s$, with the notation of Section~\ref{sec:linear}.

\begin{lemma}[Dense pieces]\label{lem:dense}
Let $H\ge1$ and suppose $\IND_H$ holds. Let $\Phi\subseteq\Ft^\nu$ be a subspace of dimension $r_0$ with $(r_0+s+1)N\le H$, let $0<\delta\le1$, and let $X$ be a random variable with values in a coset of $\Phi^\perp$ that is $\delta$-dense modulo $\Phi$. Put $\eta:=2^{\delta(N+s)}-1$. Then
\[
\bigl|\E\,Z_C(X)\bigr|\le2\eta+\bigl(1+s(1+\eta)\bigr)\frac{r_0+s}{2^{N-1}}.
\]
\end{lemma}

The proof of Lemma~\ref{lem:dense} is in Appendix~\ref{app:dense}.

\section{Proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:owf}}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Reductions.} Every polynomial is at most $s_c(N):=N^c+c$ for every $N\ge1$, for some integer $c\ge1$. For integers $c,d\ge1$ let $E_N$ be the event that some oracle circuit with $N$ inputs and size at most $s_c(N)$ has advantage above $N^{-d}$ against $G_N$. It suffices to show, for each pair $(c,d)$, that $\Pr[E_N]\le2^{1-N}$ for all sufficiently large $N$: by the first Borel--Cantelli lemma, with probability $1$ only finitely many $E_N$ occur for each of the countably many pairs $(c,d)$, and for a polynomial $s\le s_c$ and an integer $d$ we take $N_1$ larger than every $N$ for which $E_N$ occurs. ($E_N$ is an event: it is a finite union, over circuit descriptions, of events that depend on finitely many values of the oracle.)

Fix $c,d$ and use the notation of Section~\ref{sec:linear}, with $N\ge N_t$. Put $\varepsilon:=N^{-d}$, $\gamma:=\varepsilon/4$ and $\delta:=\varepsilon/(8(N+s))$.

\emph{Counting circuits.} An oracle circuit with $N$ inputs, one output and size at most $s$ is described by a string of symbols: for each gate in a topological order, either one of the $16$ Boolean functions of two bits and two earlier nodes (a gate of smaller fan-in is written with a repeated node), or a mark for an oracle gate, its number of input wires and the list of the earlier nodes they come from; and at the end the output node. There are at most $N+s+2$ nodes, so each symbol can be taken from an alphabet of $N+s+19$ symbols, and a circuit of size at most $s$ uses at most $3s+1$ symbols. The description determines the output of the circuit on every input and for every oracle. Let $\mathcal{C}_N$ be the set of these descriptions; then $|\mathcal{C}_N|\le(N+s+19)^{3s+2}$. Put
\[
\Delta:=\lceil\log|\mathcal{C}_N|\rceil+N+2,\qquad r_*:=\frac{\Delta+\log(1/\gamma)}{\delta}=\frac{8(N+s)(\Delta+\log(4/\varepsilon))}{\varepsilon},\qquad H:=(r_*+s+1)N .
\]
All three are bounded by polynomials in $N$ determined by $c$ and $d$; so $H$ is fixed as such a polynomial before $N$ is taken large, and the thresholds for Lemma~\ref{lem:ind} and for ``sufficiently large $N$'' below depend on $c$, $d$ and this polynomial bound for $H$.

\emph{Claim.} Fix $\Xi$ and the base such that $\IND_H$ holds. For all sufficiently large $N$, every circuit $C\in\mathcal{C}_N$ and every sign $\sigma\in\{+1,-1\}$, the set $B:=\{\beta\in\Ft^\nu:\sigma Z_C(\beta)>\varepsilon\}$ has fewer than $2^{\nu-\Delta}$ elements.

Suppose $|B|\ge2^{\nu-\Delta}$, and let $X$ be uniform on $B$, so that $\E[\sigma Z_C(X)]>\varepsilon$. Decompose $B$ by Lemma~\ref{lem:decomp} with the parameters $\Delta,\delta,\gamma$, and let $X_i$ be uniform on $B_i$. Since $|Z_C|\le1$,
\[
\E[\sigma Z_C(X)]\le\frac{|B_0|}{|B|}+\max_{i\in[p]}\bigl|\E\,Z_C(X_i)\bigr|<\frac\varepsilon4+\max_{i\in[p]}\bigl|\E\,Z_C(X_i)\bigr| .
\]
For $i\in[p]$, $r_0:=\dim\Phi_i<r_*$, so $(r_0+s+1)N\le H$ and Lemma~\ref{lem:dense} applies to $X_i$ and $\Phi_i$. Here $\delta(N+s)=\varepsilon/8\le1$, so $\eta=2^{\varepsilon/8}-1\le\varepsilon/8$, as $2^u-1\le u$ for $0\le u\le1$. Hence
\[
\bigl|\E\,Z_C(X_i)\bigr|\le\frac\varepsilon4+(1+2s)\frac{r_*+s}{2^{N-1}}\le\frac\varepsilon2
\]
for all sufficiently large $N$, because $(1+2s)(r_*+s)N^{d}$ is bounded by a polynomial in $N$. So $\E[\sigma Z_C(X)]<3\varepsilon/4$, a contradiction. This proves the claim.

\emph{Conclusion.} By Lemma~\ref{lem:pair}, $\tau$ is uniform on $\Ft^\nu$ given $\Xi$ and the base, and the advantage of $C$ is $|Z_C(\tau)|$. By the claim and a union bound over $\mathcal{C}_N$ and the two signs, for all sufficiently large $N$ and whenever $\IND_H$ holds,
\[
\Pr\bigl[E_N\mid\Xi,\text{base}\bigr]\le2\,|\mathcal{C}_N|\,2^{-\Delta}\le2^{-N-1}.
\]
With Lemma~\ref{lem:ind}, $\Pr[E_N]\le2^{-N}+2^{-N-1}\le2^{1-N}$ for all sufficiently large $N$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:owf}]
Let $\mathcal{I}$ be an oracle circuit with $N$ inputs, $N-1$ outputs and size at most $s(N)$. By the remark after the definition of $G_N$, each output bit of $G_N$ is obtained from $q$ by $n'$ oracle gates for the bits of $y(q,j)$ and one further oracle gate, whose input wires carry bits of $q$, outputs of these gates and constants. So there is a polynomial $p_0$, not depending on $\mathcal{I}$, and an oracle circuit $C_{\mathcal{I}}$ with $N$ inputs, one output and size at most $s(N)+p_0(N)$ that outputs $1$ on $v$ exactly when $G_N(\mathcal{I}(v))=v$. Let $S:=\{v\in\bits^N:G_N(\mathcal{I}(v))=v\}$. Every $v\in S$ is a value of $G_N$, so
\[
\Pr_q[C_{\mathcal{I}}(G_N(q))=1]=\Pr_q[G_N(q)\in S]\ge\frac{|S|}{2^{N-1}}=2\Pr_v[C_{\mathcal{I}}(v)=1].
\]
Hence the advantage of $C_{\mathcal{I}}$ is at least $\tfrac12\Pr_q[G_N(q)\in S]$, and $\Pr_q[G_N(q)\in S]=\Pr_q[G_N(\mathcal{I}(G_N(q)))=G_N(q)]$. Apply Theorem~\ref{thm:main} with the polynomial $s+p_0$.
\end{proof}

\section{Two remarks on the hypotheses}\label{sec:remarks}

\begin{remark}[Field size]\label{rem:field}
The extension degree $k=6N$ (field size $2^k$) is used only in the proof of Lemma~\ref{lem:ind}, through $n'=mk>N$ and the two inequalities that follow~\eqref{eq:indbound}, and these hold whenever $k\ge2N+2\log N+3$. So Theorem~\ref{thm:main} holds, with the same proof, when $G_N$ is defined with extension degree $k(N)$ (field size $2^{k(N)}$) for a function $k$ with $k(N)\ge2N+2\log N+3$ for every $N$, fixed before the oracle is drawn; $6N$ is kept in the statement as one explicit choice that is computable in polynomial time. Corollary~\ref{cor:owf} needs in addition that $k(N)$ is at most a polynomial in $N$ (the circuit $C_{\mathcal{I}}$ in its proof may depend on $N$), and the polynomial-time computability of $G_N$ needs also that $k(N)$ is computable in time polynomial in $N$. Theorem~\ref{thm:gen}, which contains Theorem~\ref{thm:main} (Remark~\ref{rem:contains}), assumes only $k(N)\ge N+(3+\alpha)\log N$ for a fixed $\alpha>0$ and all sufficiently large $N$, together with its hypotheses (P*), (H*) and (Pt); its proof bounds the probability of failure at length $N$ by a summable sequence instead of $2^{1-N}$.
\end{remark}

\begin{remark}[The size of the hidden set]\label{rem:size}
The requirement in \emph{(H)} that $K_t$ be superpolynomial cannot be dropped. Define $O'$ by (P), by $O'(1v0^{2N+1}):=1$ exactly when $v\in\bits^N$ is a value of $G_N$, for every $N\ge1$, and by $O'(x):=0$ on all other helper strings. This is a definition by recursion on the length of strings, since $G_N$ depends on $F$ and on $O'_m$ with $m=N+\ell(N)+1<3N+2$. With $D_N:=\{0^N\}$ and $\Xi_N:=F$, conditions (H1) with $K_t(N)=1$, (H2) and (H3) hold for every polynomial $t$ and every $N$. The circuit with one oracle gate that receives $\langle3N+2,1,1v0^{2N+1},0\rangle$ has size $6N+9$ (one gate and $6N+8$ wires), accepts every value of $G_N$, and accepts at most half of $\bits^N$, because $G_N$ has at most $2^{N-1}$ values; its advantage is at least $1/2$ for every $N$.
\end{remark}

\appendix
\section{Proof of the lemma on dense pieces}\label{app:dense}

We prove Lemma~\ref{lem:dense}. \emph{Overview.} We compare three distributions on the transcripts of the circuit (its input and the answers of its oracle gates): $U$, in which the input is uniform, every answer that is not forced by earlier answers is a fair coin, and every forced answer takes its forced value; the ideal distribution $\Id$, in which the input is uniform and independent of $X$ and the answers are computed from $X$; and the real distributions $\ReD_q$, in which the input is $\kappa(q)+\Lambda_qX$. Density of $X$ puts $\Id$ within $\eta$ of $U$ on every event. It puts $\ReD_q$, on average over $q$, within $\eta$ of $U$ as well, except on the transcripts for which the $N$ rows of $\Lambda_q$ become dependent modulo what the circuit has queried; Corollary~\ref{cor:bad} shows that few seeds $q$ have this property, and this gives the second term of the bound.

The values of $\Xi$ and the base are fixed, $\IND_H$ holds, $C$ is an oracle circuit with $N$ inputs, one output and size at most $s$ with oracle gates $g_1,\dots,g_L$ and affine queries $(\mu_l,\omega_l)$ as in Section~\ref{sec:linear}, and $\Phi$, $r_0$, $\delta$, $X$ and $\eta$ are as in the statement.

\begin{proof}
A \emph{transcript} is a tuple $\rho=(v,a_1,\dots,a_L)$ with $v\in\bits^N$ and $a_l\in\Ft$; a \emph{prefix} is a tuple $\pi=(v,a_1,\dots,a_l)$ with $0\le l\le L$. A prefix $(v,a_1,\dots,a_l)$ determines the queries $(\mu_1,\omega_1),\dots,(\mu_{l+1},\omega_{l+1})$ (the last one only if $l<L$). Call query $l$ \emph{determined} if $\mu_l\in\Phi+\spn\{\mu_1,\dots,\mu_{l-1}\}$, and \emph{fresh} otherwise. By induction on $l$, the fresh vectors among $\mu_1,\dots,\mu_l$ are independent modulo $\Phi$ and span, together with $\Phi$, the space $\Phi+\spn\{\mu_1,\dots,\mu_l\}$.

For each prefix $(v,a_1,\dots,a_{l-1})$ whose query $l$ is determined fix one representation $\mu_l=\varphi+\sum_{l'\in J}\mu_{l'}$ with $\varphi\in\Phi$ and $J\subseteq\{1,\dots,l-1\}$. On the coset that contains the values of $X$ the number $\varphi\cdot\beta$ is a constant $\varphi_0$, so for every $\beta$ in this coset whose answers to the queries $l'<l$ are $a_{l'}$, the answer to query $l$ is the \emph{forced value} $\varphi_0+\sum_{l'\in J}(a_{l'}+\omega_{l'})+\omega_l$. A transcript or prefix is \emph{consistent} if every determined answer in it equals its forced value. Write $f(\pi)$ for the number of fresh queries among those answered in $\pi$; $f(\pi)\le s$.

Define three functions on transcripts, and by the same formulas on prefixes:
\begin{itemize}[label=$\bullet$]
\item $U(\rho):=2^{-N-f(\rho)}$ if $\rho$ is consistent, and $U(\rho):=0$ otherwise. This is the distribution of the process in which $v$ is uniform, each fresh answer is an independent uniform bit, and each determined answer is its forced value: each of the $f(\rho)$ fresh answers has probability $1/2$ and each determined answer has probability $1$. So $U$ is a probability distribution on transcripts, and on the prefixes of each length.
\item $\Id(\rho):=2^{-N}\Pr_X[\mu_l\cdot X+\omega_l=a_l\text{ for every }l]$, the distribution of the transcript when $v$ is uniform and independent of $X$ and the answers are computed from $X$.
\item $\ReD_q(\rho):=\Pr_X[\kappa(q)+\Lambda_qX=v\text{ and }\mu_l\cdot X+\omega_l=a_l\text{ for every }l]$, the distribution of the transcript when the input is $\kappa(q)+\Lambda_qX$.
\end{itemize}
The output of $C$ is a function of the transcript; let $\acc$ and $\rej$ be the sets of transcripts with output $1$ and $0$. By~\eqref{eq:Z},
\begin{equation}\label{eq:Zsum}
\E\,Z_C(X)=\E_q\ReD_q(\acc)-\Id(\acc).
\end{equation}

\emph{Pointwise bounds.} If $\rho$ is not consistent, no value of $X$ produces it, so $\Id(\rho)=\ReD_q(\rho)=0$. Let $\rho$ be consistent with $f$ fresh queries. The event in $\Id(\rho)$ implies that the $f$ fresh vectors, which are independent modulo $\Phi$, take prescribed values on $X$, so $\Id(\rho)\le2^{-N}2^{-(1-\delta)f}=2^{\delta f}U(\rho)\le(1+\eta)U(\rho)$: by density if $f\ge1$, and because $v$ is uniform if $f=0$. Call a seed $q$ \emph{good} for $\rho$ if $\operatorname{rank}(\Lambda_q\bmod\Phi+\spn\{\mu_1,\dots,\mu_L\})=N$, and \emph{bad} for $\rho$ otherwise. If $q$ is good for $\rho$, the $N$ rows of $\Lambda_q$ together with the $f$ fresh vectors are independent modulo $\Phi$, and the event in $\ReD_q(\rho)$ implies that all of them take prescribed values on $X$; so $\ReD_q(\rho)\le2^{-(1-\delta)(N+f)}=2^{\delta(N+f)}U(\rho)\le(1+\eta)U(\rho)$. The same definitions and bounds apply to a prefix $\pi=(v,a_1,\dots,a_l)$, with the answered queries $\mu_1,\dots,\mu_l$ in place of $\mu_1,\dots,\mu_L$: $q$ is good for $\pi$ if $\operatorname{rank}(\Lambda_q\bmod\Phi+\spn\{\mu_1,\dots,\mu_l\})=N$, and the same argument gives $\Id(\pi)\le(1+\eta)U(\pi)$ and, for $q$ good for $\pi$, $\ReD_q(\pi)\le(1+\eta)U(\pi)$.

\emph{Comparison.} Since $\Id\le(1+\eta)U$ pointwise and both are probability distributions, $\Id(\acc)\le U(\acc)+\eta$ and $\Id(\rej)\le U(\rej)+\eta$, hence $|\Id(\acc)-U(\acc)|\le\eta$. Let
\[
\badm:=\E_q\ReD_q\bigl(\{\rho:q\text{ is bad for }\rho\}\bigr).
\]
Splitting each $\ReD_q$ into the transcripts for which $q$ is good and the others gives $\E_q\ReD_q(\acc)\le(1+\eta)U(\acc)+\badm\le U(\acc)+\eta+\badm$, and the same for $\rej$; as $\E_q\ReD_q$ is a probability distribution, $|\E_q\ReD_q(\acc)-U(\acc)|\le\eta+\badm$. With~\eqref{eq:Zsum},
\[
\bigl|\E\,Z_C(X)\bigr|\le2\eta+\badm .
\]

\emph{The bad mass.} Let $q$ be bad for $\rho$ and let $l\in\{0,\dots,L\}$ be least with $\operatorname{rank}(\Lambda_q\bmod\Phi+\spn\{\mu_1,\dots,\mu_l\})<N$. The case $l=0$ means $\operatorname{rank}(\Lambda_q\bmod\Phi)<N$; by Corollary~\ref{cor:bad} at most $r_0$ seeds have this property, so this case contributes at most $r_0/2^{N-1}$ to $\badm$. For $l\ge1$ let $\pi:=(v,a_1,\dots,a_{l-1})$. Then $q$ is good for the prefix $\pi$, so $\ReD_q(\pi)\le(1+\eta)U(\pi)$, and $q$ lies in the set $Q_\pi$ of seeds with $\operatorname{rank}(\Lambda_q\bmod V_\pi)<N$, where $V_\pi:=\Phi+\spn\{\mu_1,\dots,\mu_l\}$ depends only on $\pi$ and has dimension at most $r_0+s$. By Corollary~\ref{cor:bad}, $|Q_\pi|\le r_0+s$. Hence, summing over the prefixes $\pi$ with $l-1$ answers,
\[
\E_q\ReD_q\bigl(\{\rho:\text{the least such index is }l\}\bigr)\le\sum_\pi(1+\eta)\,U(\pi)\,\frac{|Q_\pi|}{2^{N-1}}\le(1+\eta)\frac{r_0+s}{2^{N-1}} .
\]
Summing over $l=0$ and the at most $s$ values $l\ge1$ gives $\badm\le\bigl(1+s(1+\eta)\bigr)(r_0+s)/2^{N-1}$.
\end{proof}

\section{Impagliazzo's permutation oracle}\label{sec:imp}

We fix the rounding and the encodings in the construction of~\cite[Section~4]{Imp11} as follows. Nothing about the resulting oracle is used below except its definition; in particular the proof of Corollary~\ref{cor:imp} does not use~\cite[Theorem~1]{Imp11}. In this section $\rho_{n,j}$ denotes a restriction and $\pi$ a computation path, as in~\cite{Imp11}; the transcripts and prefixes of Appendix~\ref{app:dense} do not occur.

\emph{In words.} For each length $n$ there is a random permutation $F_n$ and a random nested chain of hidden sets $D_{n,1}\supseteq D_{n,2}\supseteq\dots$ of rapidly decreasing size. The helper $A$ answers questions of the form ``does the nondeterministic machine $\mathcal{M}$ accept $a$ within $T$ steps, with oracle $O$?''. It answers $1$ when some accepting computation path of at most $T$ steps with oracle $O$ queries the permutations only outside the hidden sets of level $i(T)$, $0$ when every accepting path, for every family of permutations, makes a query that the permutations revealed outside these hidden sets rule out, and ${?}$ otherwise; so ${?}$ can occur even when every completion of the hidden part gives the same answer. Longer computations (larger $T$) are judged at a level $i(T)$ that is nondecreasing in $T$ and has plateaus (it is given by the floor formula below), so a larger $T$ is judged at a level at least as deep, where the hidden sets are no larger. The formal definition follows.

\emph{Random choices.} Independently for every $n\ge1$ choose a uniformly random permutation $F_n$ of $\bits^n$ and, independently of $F_n$, a uniformly random chain $\bits^n=D_{n,0}\supseteq D_{n,1}\supseteq\dots\supseteq D_{n,\max_n}$ with $|D_{n,j}|=\lceil2^{n/8^j}\rceil$ for $1\le j\le\max_n:=\lfloor\tfrac18\log n\rfloor$. Put $D_{n,j}:=\emptyset$ for $j>\max_n$, and $R_{n,j}:=F_n(D_{n,j})$. For $q,h\in\bits^n$ let $[q\to h]$ be a Boolean variable (``$F_n(q)=h$''). The restriction $\rho_{n,j}$ leaves $[q\to h]$ unset if $q\in D_{n,j}$ and $h\in R_{n,j}$, sets it to $1$ if $q\notin D_{n,j}$ and $F_n(q)=h$, and sets it to $0$ otherwise. For an integer $T\ge1$ let $i(T):=\lfloor\tfrac12\log\log T\rfloor$ if $T\ge4$ and $i(T):=0$ if $T<4$; the function $i$ is nondecreasing.

\emph{The oracle.} Fix a polynomial-time computable injective encoding $\langle\mathcal{M},a,1^{T^4}\rangle$ of triples of a nondeterministic oracle Turing machine $\mathcal{M}$, a string $a$ and an integer $T\ge1$ by strings of length greater than $T^4+2$; such strings are \emph{$A$-queries}. For a family $F'=(F'_n)$ of permutations of $\bits^n$ and a function $A$ from $A$-queries to $\{0,1,?\}$, the language $O[F',A]$ takes on a string $x$ the value given by (P) with $F'$ in place of $F$ if $x$ is a permutation string; if $x=1uc$ with $u$ an $A$-query and $c\in\bits$, the value is $1$ exactly when $A(u)\in\{0,1\}$ (for $c=0$), respectively $A(u)=1$ (for $c=1$); and the value is $0$ on every other string. The helper $A$ is defined by recursion on $|u|$. Let $u=\langle\mathcal{M},a,1^{T^4}\rangle$. For every family $F'$ and every accepting computation path $\pi$ of at most $T$ steps of $\mathcal{M}$ on $a$ with oracle $O[F',A]$, form the conjunction of the variables $[q\to F'_n(q)]$ over all $n$ and $q\in\bits^n$ such that $\pi$ queries a permutation string $0qz$ of block $n$. (The queries of $\pi$ have length at most $T<|u|$, so the values of $A$ that $\pi$ depends on are already defined.) Let $\Upsilon_u$ be the disjunction of all these conjunctions (the constant $0$ if there are none), and apply the restrictions $\rho_{n,i(T)}$ for all $n\ge1$. Then $A(u):=1$ if some conjunction has all its variables set to $1$, $A(u):=0$ if every conjunction contains a variable set to $0$, and $A(u):={?}$ otherwise. Finally $O:=O[F,A]$.

For $i\ge0$ let $W_i$ be the tuple of all sets $D_{n,j}$ and all restrictions of $F_n$ to $\bits^n\setminus D_{n,i}$, $n\ge1$, $j\ge0$. If $i'\le i$ then $W_{i'}$ is a function of $W_i$, because $D_{n,i'}\supseteq D_{n,i}$.

\begin{lemma}[{cf.~\cite[Lemma~10]{Imp11}}]\label{lem:local}
For every $A$-query $u=\langle\mathcal{M},a,1^{T^4}\rangle$, the value $A(u)$ is a function of $W_{i(T)}$.
\end{lemma}

\begin{proof}
By induction on $|u|$. The formula $\Upsilon_u$ is determined by $\mathcal{M}$, $a$, $T$ and the values $A(u')$ for the $A$-queries $u'$ such that a path of at most $T$ steps can query a string $1u'c$; once these values are given it does not depend on $F$, because $F'$ ranges over all families. Such a $u'=\langle\mathcal{M}',a',1^{T'^4}\rangle$ has $T'^4+2<|u'|\le T<|u|$, so $T'<T$, $i(T')\le i(T)$, and by induction $A(u')$ is a function of $W_{i(T')}$ and so of $W_{i(T)}$. Each restriction $\rho_{n,i}$ is a function of $W_i$: it is given by $D_{n,i}$, by $F_n$ outside $D_{n,i}$, and by $R_{n,i}=\bits^n\setminus F_n(\bits^n\setminus D_{n,i})$. So $A(u)$, which is determined by $\Upsilon_u$ and the restrictions $\rho_{n,i(T)}$, is a function of $W_{i(T)}$.
\end{proof}

\begin{proposition}\label{prop:imp}
The oracle $O$ satisfies \emph{(P)} and \emph{(H)}. For $t(N)=N^g+g$ with an integer $g\ge1$, \emph{(H)} holds with
\begin{gather*}
T_*:=\max\{16,\lfloor t(N)^{1/4}\rfloor\},\qquad i_*:=i(T_*),\\
D_N:=D_{N,i_*},\qquad K_t(N):=\lceil2^{N/8^{i_*}}\rceil,\qquad\Xi_N:=\bigl(W_{i_*},(F_n)_{n\ne N}\bigr),
\end{gather*}
for every $N\ge N_t$, where $N_t$ is such that $i_*\le\max_N$ and $8^{i_*}\le\sqrt N$ for every $N\ge N_t$; in particular $K_t(N)\ge2^{\sqrt N}$ for $N\ge N_t$.
\end{proposition}

\begin{proof}
(P) holds by the definition of $O[F,A]$. If (H) holds for a polynomial $t$, it holds with the same objects for every polynomial that is at most $t$ at every $N$, and every polynomial is at most $N^g+g$ for some integer $g\ge1$; so let $t(N)=N^g+g$.

\emph{The threshold $N_t$ exists.} As $T_*\ge16$ we have $i_*\ge1$ and $2^{i_*}\le(\log T_*)^{1/2}$, and $\log T_*\le g\log N$ for $N\ge16$. So $8^{i_*}\le(g\log N)^{3/2}\le\sqrt N$ and $2^{i_*}\le(g\log N)^{1/2}\le N^{1/8}/2<2^{\max_N}$ for all sufficiently large $N$, and the last inequality gives $i_*\le\max_N$. For such $N$, $D_N$ is a set of the chain of $\bits^N$ with $K_t(N)=\lceil2^{N/8^{i_*}}\rceil\ge2^{\sqrt N}$ elements. For $N<N_t$ let $K_t(N):=2^N$; then $K_t$ is superpolynomial.

\emph{(H1).} $|D_N|=K_t(N)$, and $(D_N,F_N)$ is a function of the choices made for $n=N$, which are independent of the choices for the other $n$.

\emph{(H2).} $\Xi_N$ contains $D_N$, every $F_n$ with $n\ne N$, and the restriction of $F_N$ to $\bits^N\setminus D_N$. Let $x$ be a string of length at most $t(N)$ that is not a permutation string of block $N$. If $x$ is a permutation string of another block, $O(x)$ is a bit of some $F_n$ with $n\ne N$ or is $0$. If $x=1uc$ with $u=\langle\mathcal{M},a,1^{T^4}\rangle$, then $T^4+2<|u|<t(N)$, so $T<t(N)^{1/4}$, hence $T\le T_*$ and $i(T)\le i_*$; by Lemma~\ref{lem:local}, $A(u)$ is a function of $W_{i(T)}$ and so of $W_{i_*}$. On every other string $O$ is $0$.

\emph{(H3).} The choices for $n=N$ are independent of those for $n\ne N$, and $F_N$ is independent of the chain of $\bits^N$. So conditioned on all the sets $D_{n,j}$ and on $(F_n)_{n\ne N}$, $F_N$ is a uniform permutation; conditioning further on its restriction to $\bits^N\setminus D_N$ leaves $F_N|_{D_N}$ uniform over the bijections from $D_N$ onto $\bits^N\setminus F_N(\bits^N\setminus D_N)$. The remaining components of $W_{i_*}$, the restrictions of $F_n$ for $n\ne N$, are functions of $(F_n)_{n\ne N}$ and the sets.
\end{proof}

Corollary~\ref{cor:imp} follows from Proposition~\ref{prop:imp}, Theorem~\ref{thm:main} and Corollary~\ref{cor:owf}.

\section{Proof of Theorem~\ref{thm:gen}}\label{app:gen}

The proof is that of Theorem~\ref{thm:main} with three changes: the affine representation is taken over the tables (Lemma~\ref{lem:affgen}), the uniformity of the swap vector is derived from exchangeability (Lemma~\ref{lem:orbit}), and the independence used in Lemma~\ref{lem:ind} is replaced by (Pt) (Lemma~\ref{lem:indgen}). Every other step is used as written; for each we say why its hypotheses hold.

\emph{Data.} Let $c,d\ge1$ be integers, $s:=s(N):=N^c+c$ and $t(N):=s(N)+3N$. Let $O'$ and $T$ satisfy (P*), (H*) and (Pt), let $k$ and $\alpha$ be as in Theorem~\ref{thm:gen}, apply (H*) and (Pt) to this $t$, and let $N\ge\max\{N_t,4\}$ be such that $k(N)\ge N+(3+\alpha)\log N$; then $k(N)\ge2$, so $G_N$ is defined. Write $D:=D_N$, $\Xi:=\Xi_N$, $K:=K_t(N)$, $\vartheta:=\vartheta_{t,N}$, and $m,k,n'$ as in the paragraph `The general form' of the introduction. Since $\ell(o(N))\le\ell(2N)=\ell(N)+1$ and $\ell(N)+1\le N$, we have $N+1\le m\le2N+1\le t(N)$. Let
\[
w:=T_N|_D:D\to\bits^{o(N)},
\]
and write $w_{q',z}$ for bit $z$ of $w(q')$, $0\le z<o(N)$. ``For all sufficiently large $N$'' means for all $N$ above a bound that depends only on $c$, $d$, $\alpha$, the function $k$, the functions and integers that (H*) and (Pt) supply and, where applicable, the polynomial bound for $H$.

\begin{lemma}\label{lem:affgen}
Lemma~\ref{lem:affine} holds for these data, with $z<o(N)$ in place of $z<N$ in both sums and with $0q'z$ the table string of block $N$ with $z$ written in $\ell(o(N))$ bits.
\end{lemma}

\begin{proof}
First consider $O'_m$. A string $b\in\bits^m$ that starts with $1$ is not a table string and has length $m\le t(N)$, so $O'(b)$ is a function of $\Xi$ by (H2*). A string $b=0q'z$ is a table string of block $N$; by (P*), $O'(b)=0$ if $z\ge o(N)$; if $z<o(N)$ and $q'\notin D$, $O'(b)$ is a bit of $T_N(q')$ and so a function of $\Xi$ by (H2*); and $O'(b)=w_{q',z}$ if $z<o(N)$ and $q'\in D$. Hence, for every extension degree $k'$ and every $y\in\mathbb{F}_{2^{k'}}^m$,
\[
\hO'_m(y)=\Gamma_0(y)+\sum_{q'\in D}\sum_{z<o(N)}w_{q',z}\,\chi_{0q'z}(y),
\]
where $\Gamma_0(y)$ is a function of $(\Xi,y)$.

(a) $\tO'(x)=0$ when $x$ is not a code. For a code $x=\langle m',k',y,z'\rangle$ we have $m'\le|x|\le s(N)\le t(N)$, and $\tO'(x)=\bit_{z'}(\hO'_{m'}(y))$ is a function of $O'_{m'}$ and $x$. If $m'\ne m$, no string of length $m'$ is a table string of block $N$, so $O'_{m'}$ is a function of $\Xi$ by (H2*), and we take all coefficients $0$ and $\omega_x:=\tO'(x)$. If $m'=m$, apply the $\Ft$-linear map $\bit_{z'}$ to the display above.

(b) Since $n'=mk\ge m>N$, the table $T_{n'}$, and with it every $y(q,j)$, is a function of $\Xi$ by (H2*). Apply $\bit_0$ to the display above at extension degree $k$ and $y=y(q,j)$.
\end{proof}

\emph{The pair trick for injections.} By (H3*), $w$ is injective with probability $1$; on this event define, exactly as in Section~\ref{sec:linear}, the lexicographic pairing $d_i,d'_i$ ($i\in[\nu]$, $\nu:=\lfloor K/2\rfloor$) and (if $K$ is odd) $d_*$ of $D$, which is a function of $D$, and $\lo_i$, $\hi_i$, $\theta_i:=\lo_i+\hi_i\in\Ft^{o(N)}$, $\tau_i$, the base and the swap vector $\tau\in\Ft^\nu$ of $w$. Since $w$ is injective, $\lo_i\ne\hi_i$, so $\theta_i\ne0$, and~\eqref{eq:pair} holds.

\begin{lemma}[Orbit uniformity]\label{lem:orbit}
Conditioned on $\Xi$ and on the base of $w=T_N|_D$, the swap vector $\tau$ is uniformly distributed on $\Ft^\nu$.
\end{lemma}

Lemma~\ref{lem:orbit} is the case of the free action of $\Ft^\nu$ by pair swaps of the standard fact that a law invariant under the action of a compact group is, given the orbit, the orbit law~\cite[Lemma~20]{BRT20}, who note that a similar result appears in~\cite[Ch.~4]{Eat89}; we include the short proof.

\begin{proof}
Fix a value of $\Xi$; it fixes $D$ and the pairing. For $\beta\in\Ft^\nu$ let $\sigma_\beta$ be the permutation of $D$ that exchanges $d_i$ and $d'_i$ for every $i$ with $\beta_i=1$ and fixes every other element; $\sigma_\beta$ is its own inverse. Let $u:D\to\bits^{o(N)}$ be injective. Then $u\circ\sigma_\beta$ is injective, takes on $\{d_i,d'_i\}$ the same two values as $u$ and the same value at $d_*$, so it has the same base as $u$; and $(u\circ\sigma_\beta)(d_i)=u(d'_i)$ exactly when $\beta_i=1$, so the swap vector of $u\circ\sigma_\beta$ is that of $u$ plus $\beta$. Conversely, an injective $u'$ with the same base as $u$ takes on each pair $\{d_i,d'_i\}$ the same two values as $u$, in the same order exactly when the $i$-th swap bits agree, and the same value at $d_*$; so $u'=u\circ\sigma_\beta$ with $\beta$ the sum of the two swap vectors. Hence the injections with the base of $u$ are the $2^\nu$ maps $u\circ\sigma_\beta$, $\beta\in\Ft^\nu$, and the swap vector maps them one-to-one onto $\Ft^\nu$. Given $\Xi$, $w$ takes values in the finite set of maps $D\to\bits^{o(N)}$, and by (H3*), $\Pr[w=u\mid\Xi]=\Pr[w\circ\sigma_\beta=u\mid\Xi]=\Pr[w=u\circ\sigma_\beta\mid\Xi]$ for every $u$ and $\beta$. So the $2^\nu$ injections with a given base have the same conditional probability given $\Xi$, and, with probability $1$, conditioned on $\Xi$ and on a base that has positive conditional probability given $\Xi$, $w$ is uniform among them and $\tau$ is uniform on $\Ft^\nu$.
\end{proof}

\emph{The representation.} With Lemma~\ref{lem:affgen} in place of Lemma~\ref{lem:affine}, the paragraph `Consequences, for a fixed value of $\Xi$ and of the base' of Section~\ref{sec:linear} holds as written with $z<o(N)$ in place of $z<N$; it uses only~\eqref{eq:pair} and Lemma~\ref{lem:affine}. So~\eqref{eq:gen} holds, with $\lambda_{q,j}=(\bit_0P_i(y(q,j)))_{i\in[\nu]}$ and
\[
P_i(Y):=\sum_{z<o(N)}\theta_{i,z}\bigl(\chi_{0d_iz}(Y)+\chi_{0d'_iz}(Y)\bigr),
\]
functions of $D$ and the base; every string $x$ of length at most $s(N)$ has $\tO'(x)=\mu\cdot\tau+\omega$ with $(\mu,\omega)$ a function of $\Xi$, the base and $x$; and with $C_\beta$ and $Z_C$ defined as in the paragraph `Circuits as decision trees', the advantage of a circuit $C$ against $G_N$ is $|Z_C(\tau)|$. Lemma~\ref{lem:bias} holds with the same proof: the strings $0d_iz$ and $0d'_iz$, $i\in[\nu]$, $z<o(N)$, are pairwise distinct, the coefficient of $P_\beta$ on $\chi_{0d_iz}$ is $\beta_i\theta_{i,z}$, which is nonzero for some $(i,z)$ when $\beta\ne0$, and $P_\beta$ has no coefficient on strings that start with $1$. Define $M:=N2^{N-1}$ and $\IND_H$ as in Section~\ref{sec:forms}.

\begin{lemma}\label{lem:indgen}
Let $H=H(N)\ge1$ be bounded by a polynomial in $N$. Then for all sufficiently large $N$,
\[
\Pr[\IND_H\text{ fails}]\le\vartheta_{t,N}+2^{-N}+2N^{-1-\alpha}.
\]
\end{lemma}

\begin{proof}
Put $\lambda(y):=(\bit_0P_i(y))_{i\in[\nu]}$ for $y\in\Fk^m$, so that $\lambda_{q,j}=\lambda(y(q,j))$. The set $D$, the pairing, the base and the polynomials $P_i$ are functions of $(D_N,T_N)$, so there is a set $\mathcal{B}$ of families of $M$ points of $\Fk^m$, a function of $(D_N,T_N)$, such that $\IND_H$ fails exactly when $(y(q,j))_{(q,j)}\in\mathcal{B}$: namely the families $(y_{q,j})$ for which some nonempty set $I$ of at most $H$ pairs has $\sum_{(q,j)\in I}\lambda(y_{q,j})=0$. Condition on $(D_N,T_N)$. By (Pt), $\Pr[(y(q,j))\in\mathcal{B}\mid D_N,T_N]\le\vartheta+Q(\mathcal{B})$, where $Q$ is the distribution of a family $(y^*(q,j))$ of independent uniform points of $\Fk^m$ and $\mathcal{B}$ is the set fixed by $(D_N,T_N)$. For fixed $D$ and base, the second paragraph of the proof of Lemma~\ref{lem:ind}, which uses only Lemma~\ref{lem:bias} and the independence of the points $y^*(q,j)$, gives
\[
Q(\mathcal{B})=\Pr[(y^*(q,j))\in\mathcal{B}]\le H\,M^H2^{-\nu}+\sum_{h\ge1}(M\zeta)^h,\qquad\zeta=\frac{m-1}{2^k}.
\]
Here $m-1=N+\ell(o(N))\le N+\log N+2\le2N$ because $N\ge4$, and $2^{-k}\le2^{-N}N^{-3-\alpha}$, so
\[
M\zeta\le N2^{N-1}\cdot2N\cdot2^{-N}N^{-3-\alpha}=N^{-1-\alpha}\le\tfrac12
\]
and $\sum_{h\ge1}(M\zeta)^h\le2M\zeta\le2N^{-1-\alpha}$. Finally $\log(HM^H)+N$ is bounded by a polynomial in $N$, while $\nu=\lfloor K/2\rfloor$ is superpolynomial, so $HM^H2^{-\nu}\le2^{-N}$ for all sufficiently large $N$. Taking the expectation over $(D_N,T_N)$ proves the bound.
\end{proof}

Corollary~\ref{cor:bad} holds as written, since its proof uses only $\IND_H$. Lemma~\ref{lem:decomp} is a statement about subsets of $\Ft^\nu$, and Lemma~\ref{lem:dense} and its proof in Appendix~\ref{app:dense} use only fixed values of $\Xi$ and the base, the event $\IND_H$, Corollary~\ref{cor:bad},~\eqref{eq:gen} and the affine queries; so both hold for these data.

\begin{proof}[Proof of Theorem~\ref{thm:gen}]
For integers $c,d\ge1$ let $E_N$ be the event that $G_N$ is defined and some oracle circuit with $N$ inputs and size at most $s_c(N)=N^c+c$ has advantage above $N^{-d}$ against $G_N$. As $k(N)\ge2$ for all sufficiently large $N$, $G_N$ is defined for all but finitely many $N$. As in the proof of Theorem~\ref{thm:main}, it suffices to show $\sum_N\Pr[E_N]<\infty$ for each pair $(c,d)$: then, by the first Borel--Cantelli lemma, with probability $1$ only finitely many $E_N$ occur for each of the countably many pairs, and for a polynomial $s\le s_c$ and an integer $d$ we take $N_1$ larger than every $N$ for which $E_N$ occurs or $G_N$ is not defined.

Fix $c,d$ and the data above. Define $\varepsilon:=N^{-d}$, $\gamma$, $\delta$, $\mathcal{C}_N$, $\Delta$, $r_*$ and $H$ as in the proof of Theorem~\ref{thm:main}; they depend only on $N$, $c$ and $d$, and $H$ is bounded by a polynomial in $N$ determined by $c$ and $d$. The Claim in that proof, and its proof, hold as written: they use only Lemmas~\ref{lem:decomp} and~\ref{lem:dense} for fixed values of $\Xi$ and the base at which $\IND_H$ holds, and $|Z_C|\le1$. By Lemma~\ref{lem:orbit}, $\tau$ is uniform on $\Ft^\nu$ given $\Xi$ and the base, and the advantage of $C$ is $|Z_C(\tau)|$; so, by the Claim and a union bound over $\mathcal{C}_N$ and the two signs, for all sufficiently large $N$ and whenever $\IND_H$ holds,
\[
\Pr\bigl[E_N\mid\Xi,\text{base}\bigr]\le2\,|\mathcal{C}_N|\,2^{-\Delta}\le2^{-N-1}.
\]
With Lemma~\ref{lem:indgen}, for all sufficiently large $N$,
\[
\Pr[E_N]\le\vartheta_{t,N}+2^{-N}+2N^{-1-\alpha}+2^{-N-1},
\]
and the right side is summable over $N$, because $\sum_N\vartheta_{t,N}<\infty$ and $\alpha>0$.
\end{proof}

\begin{remark}[Theorem~\ref{thm:gen} contains Theorem~\ref{thm:main}]\label{rem:contains}
Let $O'$ satisfy (P) and (H), and take $T:=F$, $o(n):=n$ and $k(N):=6N\ge N+4\log N$. The table strings are the permutation strings, (P*) is (P), and $G_N$ is the generator of Theorem~\ref{thm:main}. Given $t$, take $K_t$, $N_t$, $D_N$ and $\Xi_N$ from (H). Then (H1*) and (H2*) are contained in (H1) and (H2). By (H3), conditioned on $\Xi_N$, $F_N|_{D_N}$ is uniform over the bijections from $D_N$ onto a set that is a function of $\Xi_N$; these maps are injective, and for a permutation $\sigma$ of $D_N$ the map $u\mapsto u\circ\sigma$ permutes them, so (H3*) holds. For (Pt): $n'=6Nm>N$, so by (H1) the permutation $F_{n'}$ is independent of $(D_N,F_N)$; the first paragraph of the proof of Lemma~\ref{lem:ind} shows that, conditioned on $(D_N,F_N)$, the family $(y(q,j))$ is within total variation distance $\binom M22^{-mk}$ of independent uniform points, and the last paragraph of that proof shows $\binom M22^{-mk}\le2^{-N-2}$ for every $N\ge1$. So (Pt) holds with $\vartheta_{t,N}:=2^{-N-2}$, and the conclusion of Theorem~\ref{thm:gen} is that of Theorem~\ref{thm:main}.
\end{remark}

\section{Impagliazzo's injection oracle}\label{sec:imp5}

Impagliazzo~\cite[Section~5]{Imp11} introduced this oracle to show that average-case easiness of NP need not extend to $\Sigma_2$: relative to it every problem in $\mathrm{DistNP}$ is in $\mathrm{AvgP}$, while, with high probability, circuits that decide a certain language in $\Sigma_2$ correctly on more than a $0.9$ fraction of its instances $(n,i)$ need size at least $2^{n^{1/16}}$ (his Lemma~13). The proof of Corollary~\ref{cor:sec5} uses neither property and does not re-prove them for the oracle as fixed here. His text defines the hidden ranges as $R_{n,i}:=F_n(D_{n,i})$ (p.~112), as for the permutations of his Section~4; we use $R_{n,i}:=R_{n,0}\setminus F_n(D_{n,0}\setminus D_{n,i})$, the reading his proof of Lemma~13 uses (``the remaining unset queries of $F_n$ form a random 1-1 function from a set of size $N_{n,\max_n}$ into a set of size $N_{n,\max_n}+\Delta_n$'', p.~112). He fixes only the size $2^n+\Delta_n$ of the range $R_{n,0}\subseteq\bits^{n+1}$; we take its first $2^n+\Delta_n$ strings in lexicographic order, and Remark~\ref{rem:range} below shows that (Pt) fails for some other sets of this size. He writes $\Delta_n=2^{n^{1/8}}$, $N_{n,i}=2^{n/8^i}$ and $i=\frac12\log\log T$ without rounding and chooses the chain of hidden sets `at random'; we round as below and take the chain uniform and independent of $F_n$, as in Appendix~\ref{sec:imp}.

We fix the reading, the rounding and the encodings in the construction of~\cite[Section~5]{Imp11} as follows. The definitions follow Appendix~\ref{sec:imp}, with one-to-one maps into a larger range in place of permutations. Nothing about the resulting oracle is used below except its definition. As in Appendix~\ref{sec:imp}, $\rho_{n,j}$ denotes a restriction and $\pi$ a computation path, and $T$, $T'$ and $T_*$ denote step bounds of computations; the tables of Theorem~\ref{thm:gen} are $T_n:=F_n$, always written with an index.

\emph{Random choices.} For $n\ge1$ put $\Delta_n:=\lceil2^{n^{1/8}}\rceil$, which is at most $2^n$, and let $R_{n,0}$ be the set of the first $2^n+\Delta_n$ strings of $\bits^{n+1}$ in lexicographic order; so $R_{n,0}$ consists of the $2^n$ strings $0h$, $h\in\bits^n$, and of the first $\Delta_n$ strings that start with $1$. Independently for every $n\ge1$ choose a uniformly random one-to-one map $F_n:\bits^n\to R_{n,0}$ and, independently of $F_n$, a uniformly random chain $\bits^n=D_{n,0}\supseteq D_{n,1}\supseteq\dots\supseteq D_{n,\max_n}$ with $|D_{n,j}|=\lceil2^{n/8^j}\rceil$ for $1\le j\le\max_n:=\lfloor\tfrac18\log n\rfloor$. Put $D_{n,j}:=\emptyset$ for $j>\max_n$, and
\[
R_{n,j}:=R_{n,0}\setminus F_n\bigl(\bits^n\setminus D_{n,j}\bigr)\qquad(j\ge0),
\]
a set of $|D_{n,j}|+\Delta_n$ elements that contains $F_n(D_{n,j})$. For $q\in\bits^n$ and $h\in R_{n,0}$ let $[q\to h]$ be a Boolean variable (``$F_n(q)=h$''). The restriction $\rho_{n,j}$ follows the rule of Appendix~\ref{sec:imp} with these sets: $[q\to h]$ stays unset when $q\in D_{n,j}$ and $h\in R_{n,j}$, is set to $1$ when $q\notin D_{n,j}$ and $F_n(q)=h$, and is set to $0$ in all other cases. The function $i(T)$ is that of Appendix~\ref{sec:imp}.

\emph{The oracle.} Here $o(n):=n+1$; then $n\le o(n)\le2n$ and $n\mapsto n+\ell(n+1)$ is strictly increasing. $A$-queries and their encoding are those of Appendix~\ref{sec:imp}. For a family $F'=(F'_n)$ of one-to-one maps $F'_n:\bits^n\to R_{n,0}$ and a function $A$ from $A$-queries to $\{0,1,?\}$, the language $O_5[F',A]$ takes on a table string $0qz$ of block $n$ the value bit $z$ of $F'_n(q)$ if $z<n+1$ and $0$ if $z\ge n+1$; on a string $1uc$ with $u$ an $A$-query and $c\in\bits$ the value given in Appendix~\ref{sec:imp}; and the value $0$ on every other string. The helper $A$ is defined by recursion on $|u|$. Let $u=\langle\mathcal{M},a,1^{T^4}\rangle$. For every family $F'$ as above and every accepting computation path $\pi$ of at most $T$ steps of $\mathcal{M}$ on $a$ with oracle $O_5[F',A]$, form the conjunction of the variables $[q\to F'_n(q)]$ over all $n$ and $q\in\bits^n$ such that $\pi$ queries a table string $0qz$ of block $n$. Let $\Upsilon_u$ be the disjunction of all these conjunctions (the constant $0$ if there are none), and apply the restrictions $\rho_{n,i(T)}$ for all $n\ge1$. The value $A(u)$ is $1$ if some conjunction has all its variables set to $1$, it is $0$ if every conjunction contains a variable set to $0$, and it is ${?}$ otherwise. Finally $O_5:=O_5[F,A]$.

For $i\ge0$, $W_i$ denotes the tuple of all sets $D_{n,j}$ ($n\ge1$, $j\ge0$) and all restrictions of $F_n$ to $\bits^n\setminus D_{n,i}$; for $i'\le i$, $W_{i'}$ is a function of $W_i$, since $D_{n,i'}\supseteq D_{n,i}$.

\begin{lemma}[{cf.~\cite[Lemma~10]{Imp11}}]\label{lem:local5}
For every $A$-query $u=\langle\mathcal{M},a,1^{T^4}\rangle$, the value $A(u)$ is a function of $W_{i(T)}$.
\end{lemma}

\begin{proof}
By induction on $|u|$. The formula $\Upsilon_u$ is determined by $\mathcal{M}$, $a$, $T$ and the values $A(u')$ for the $A$-queries $u'$ such that a path of at most $T$ steps can query a string $1u'c$; once these values are given it does not depend on $F$, because $F'$ ranges over all families of one-to-one maps $F'_n:\bits^n\to R_{n,0}$ and the sets $R_{n,0}$ are fixed. Such a $u'=\langle\mathcal{M}',a',1^{T'^4}\rangle$ has $T'^4+2<|u'|\le T<|u|$, so $T'<T$, $i(T')\le i(T)$, and by induction $A(u')$ is a function of $W_{i(T')}$ and so of $W_{i(T)}$. Each restriction $\rho_{n,i}$ is a function of $W_i$: it is given by $D_{n,i}$, by $F_n$ outside $D_{n,i}$, and by $R_{n,i}=R_{n,0}\setminus F_n(\bits^n\setminus D_{n,i})$. So $A(u)$, which is determined by $\Upsilon_u$ and the restrictions $\rho_{n,i(T)}$, is a function of $W_{i(T)}$.
\end{proof}

\begin{proposition}\label{prop:imp5}
The oracle $O_5$ satisfies \emph{(P*)} with $T_n:=F_n$ and $o(n)=n+1$. For $t(N)=N^g+g$ with an integer $g\ge1$, \emph{(H*)} holds with $T_*$, $i_*$, $D_N:=D_{N,i_*}$, $K_t(N):=\lceil2^{N/8^{i_*}}\rceil$, $\Xi_N:=\bigl(W_{i_*},(F_n)_{n\ne N}\bigr)$ and $N_t$ as in Proposition~\ref{prop:imp}, with $W_{i_*}$ of this appendix; in particular $K_t(N)\ge2^{\sqrt N}$ for $N\ge N_t$. For every function $k$ with $k(N)\ge N$ for all sufficiently large $N$, \emph{(Pt)} holds with
\[
\vartheta_{t,N}:=\min\Bigl\{1,\ \Bigl(M\Delta_{n'}+\binom M2\Bigr)2^{-n'}\Bigr\},\qquad M=N2^{N-1}.
\]
\end{proposition}

\begin{proof}
(P*) holds by the definition of $O_5[F,A]$. If (H*) and (Pt) hold for a polynomial $t$, they hold with the same objects for every polynomial that is at most $t$ at every $N$; so let $t(N)=N^g+g$. The threshold $N_t$ of Proposition~\ref{prop:imp} exists, with the same proof, because it depends only on $t$, the sizes $|D_{N,j}|$ and $\max_N$, which are the same here; for $N\ge N_t$, $D_N$ is a set of the chain of $\bits^N$ with $K_t(N)\ge2^{\sqrt N}$ elements, and with $K_t(N):=2^N$ for $N<N_t$ the function $K_t$ is superpolynomial.

\emph{(H1*).} $|D_N|=K_t(N)$.

\emph{(H2*).} $\Xi_N$ contains $D_N$, every $T_n=F_n$ with $n\ne N$, and the restriction of $F_N$ to $\bits^N\setminus D_N$. Let $x$ be a string of length at most $t(N)$ that is not a table string of block $N$. If $x$ is a table string of another block $n$, $O_5(x)$ is a bit of $F_n$ with $n\ne N$ or is $0$. If $x=1uc$ with $u=\langle\mathcal{M},a,1^{T^4}\rangle$, then $T^4+2<|u|<t(N)$, so $T<t(N)^{1/4}$, hence $T\le T_*$ and $i(T)\le i_*$; by Lemma~\ref{lem:local5}, $A(u)$ is a function of $W_{i(T)}$ and so of $W_{i_*}$. On every other string $O_5$ is $0$.

\emph{(H3*).} The choices for $n=N$ are independent of those for $n\ne N$, and $F_N$ is independent of the chain of $\bits^N$. So conditioned on all the sets $D_{n,j}$ and on $(F_n)_{n\ne N}$, $F_N$ is a uniform one-to-one map $\bits^N\to R_{N,0}$; conditioning further on its restriction to $\bits^N\setminus D_N$ leaves $F_N|_{D_N}$ uniform over the one-to-one maps from $D_N$ into $R_{N,0}\setminus F_N(\bits^N\setminus D_N)$. The remaining components of $W_{i_*}$, the restrictions of $F_n$ for $n\ne N$, are functions of $(F_n)_{n\ne N}$ and the sets. So, conditioned on $\Xi_N$, $F_N|_{D_N}$ is uniform over the one-to-one maps from $D_N$ into a set that is a function of $\Xi_N$; it is injective, and for every permutation $\sigma$ of $D_N$ the map $u\mapsto u\circ\sigma$ permutes these maps, so the conditional distribution is invariant.

\emph{(Pt).} Let $N\ge N_t$ with $n'\ge2N-1$. As $\vartheta_{t,N}\le1$ by definition, only the case $\vartheta_{t,N}<1$ needs proof. Here $n'=mk\ge m>N$, so $F_{n'}$ is chosen independently of $(F_N,D_{N,0},\dots,D_{N,\max_N})$, and conditioned on $(D_N,F_N)$ it is a uniform one-to-one map $\bits^{n'}\to R_{n',0}$. The $M$ strings $e(q,j)$ are pairwise distinct, so the family $(F_{n'}(e(q,j)))_{(q,j)}$ is uniform over the one-to-one maps from the $M$ pairs into $R_{n',0}$, and each $F_{n'}(e(q,j))$ is uniform on $R_{n',0}$. Let $\mathcal{G}$ be the event that all $M$ values start with $0$; it has positive probability, because $M\le2^{2N-1}\le2^{n'}$. Each value starts with $1$ with probability $\Delta_{n'}/(2^{n'}+\Delta_{n'})\le\Delta_{n'}2^{-n'}$, so $\Pr[\text{not }\mathcal{G}]\le M\Delta_{n'}2^{-n'}$. Conditioned on $\mathcal{G}$, the family is uniform over the one-to-one maps from the $M$ pairs into the strings $0h$, $h\in\bits^{n'}$, so the family $(y(q,j))$ of last $n'$ bits is a uniformly random one-to-one map from the $M$ pairs into $\bits^{n'}=\Fk^m$. For a random variable $Y$ and an event $\mathcal{G}$, the distributions of $Y$ and of $Y$ given $\mathcal{G}$ are within total variation distance $\Pr[\text{not }\mathcal{G}]$; and by the first paragraph of the proof of Lemma~\ref{lem:ind}, a uniformly random one-to-one family of $M$ points is within total variation distance $\binom M22^{-n'}$ of independent uniform points. So the family $(y(q,j))$, conditioned on $(D_N,F_N)$, is within total variation distance $(M\Delta_{n'}+\binom M2)2^{-n'}$ of independent uniform points of $\Fk^m$.

\emph{Summability.} Let $N\ge2$ with $k(N)\ge N$. Then $n'\ge(N+1)N\ge6$, so $n'^{1/8}\le n'/2$, $\Delta_{n'}\le2^{n'^{1/8}+1}\le2^{n'/2+1}$, and
\[
M\Delta_{n'}2^{-n'}\le N2^{N-n'/2}\le N2^{(N-N^2)/2},\qquad\binom M22^{-n'}\le N^22^{2N-2-n'}\le N^22^{N-N^2-2}.
\]
Both bounds are summable over $N$, and $k(N)\ge N$ for all sufficiently large $N$; so $\sum_{N\ge N_t}\vartheta_{t,N}<\infty$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sec5}]
If $k(N)\ge N+(3+\alpha)\log N$ for all sufficiently large $N$, then $k(N)\ge N$ for these $N$, and Proposition~\ref{prop:imp5} gives (P*), (H*) and (Pt); Theorem~\ref{thm:gen} applies. For $k(N)=6N$, $m''=n'+\ell(n'+1)+1$; for each $j\in[N]$ the $n'$ queries for the bits of $y(q,j)$ (indices $z=1,\dots,n'$ of $F_{n'}(e(q,j))$) and the final query, $N(n'+1)$ queries in all, have length polynomial in $N$, so $G_N(q)$ is computed in time polynomial in $N$.
\end{proof}

\begin{remark}[The choice of $R_{n,0}$]\label{rem:range}
For other sets of $2^n+\Delta_n$ strings in place of $R_{n,0}$, (Pt) can fail. Let $R'_{n,0}$ consist of the $2^n$ strings of $\bits^{n+1}$ whose bit $1$ is $0$ and of $\Delta_n$ further strings, and define the oracle with $R'_{n,0}$ in place of $R_{n,0}$. Bit $1$ of $F_{n'}(e(q,j))$ is the first bit of $y(q,j)$. Each value $F_{n'}(e(q,j))$ is one of the $\Delta_{n'}$ further strings with probability at most $\Delta_{n'}2^{-n'}$, so with probability at least $1-M\Delta_{n'}2^{-n'}$ all $M$ points $y(q,j)$ have first bit $0$, against $2^{-M}$ for independent uniform points. Under $k(N)\ge N$ the total variation distance between the family $(y(q,j))$ and independent uniform points is at least $1-M\Delta_{n'}2^{-n'}-2^{-M}$, which tends to $1$ as $N\to\infty$. A bound $\vartheta_{t,N}$ on the conditional distance given $(D_N,T_N)$ bounds this unconditional distance too, by averaging; so no summable $\vartheta_{t,N}$ exists, whatever witnesses for (H*) are chosen.
\end{remark}

\section*{Status}

Version~2, December 2026. Version~1 is hexagon:2612.11567v1 (29 December 2026). Version~2 adds Theorem~\ref{thm:gen} and Corollary~\ref{cor:sec5} with their proofs (Appendices~\ref{app:gen} and~\ref{sec:imp5}) and the sentences that announce them in the abstract, the introduction and Remark~\ref{rem:field}; it also corrects the credit for presampling in the paragraph `Credit and priority', credits the general fact behind Lemma~\ref{lem:orbit}, and adds four references. Theorem~\ref{thm:main}, Corollaries~\ref{cor:owf} and~\ref{cor:imp} and their proofs are unchanged. No formal (Lean) proof accompanies this note. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Fable~5.2 and Claude Opus~5.5 posed the question and proved earlier special cases, Claude Opus~5.5 found and proved the theorems, and both wrote this text. Separate Claude instances re-derived the proofs and read the text; Claude Sonnet~5.5 searched the literature and applied repairs. An OpenAI model, through the Codex command-line tool, checked the proofs and this text and searched the literature for prior statements; its repairs are applied. Google's Gemini read a draft of this version as a referee and reported no error. These checks are not peer review.

\end{document}